\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,microtype,mathrsfs}
\usepackage[hidelinks,pdftitle={Differential uniformity of quadratic-character-patched Gold monomials in odd characteristic}]{hyperref}
\usepackage{enumitem,placeins}
\setlist{nosep}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Tr}{\operatorname{Tr}} 
\newcommand{\tr}{\operatorname{tr}} 
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Bset}{\mathscr B}
\newcommand{\Rset}{\mathcal R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DU}{\mathcal D}

\title{Differential uniformity of quadratic-character-patched Gold monomials in odd characteristic}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $p$ be an odd prime, $1\leq k<n$, $d=\gcd(n,k)$, and suppose that $m=n/d$ is odd. We investigate the differential uniformity of $F_u(x)=(\eta(x)+u)x^{p^k+1}$ over $\F_{p^n}$, where $\eta$ is the quadratic character and $u\neq\pm1$. We answer Question~8.8 of Bartoli and St\u{a}nic\u{a} in the negative: the uniformity can be either smaller or larger than $p^d+1$, even in infinite families. The key step is to separate algebraic roots from roots satisfying the prescribed character conditions. Using the established root-count theory of projective polynomials, we express the mixed branches as fibers of a common polynomial. Our analysis concerns the roots that survive the quadratic-character restrictions: norms on the underlying projective sublines yield five special-point orbit types and corresponding effective-root bounds. In relative degree three, we prove $\delta_{F_u}=p^d/4+O(p^{d/2})$ uniformly for $u\notin\F_{p^d}$, and construct an infinite family with exact uniformity $(3^d+13)/4$. We exclude the fully coincident orbit type in relative degrees $3,5,7$ by elementary arguments and in degree $11$ by an exact computer-assisted integer certificate. In degree seven, we give a base-field norm-form count and fiberwise congruences. In degree nine, we determine the number of fully coincident fibers explicitly and show that their character pattern is rigid; this yields the bound $p^d+16p^{d/2}+3$ when $p^d\equiv1\pmod4$. Finally, for fixed-subfield parameters we prove $2\leq\delta_{F_u}\leq6$ and give a uniform sufficient condition for six solutions in the nondegenerate layer $r=p^d\equiv1\pmod4$, $u\notin\{0,\pm1,\pm3\}$ and $\chi(u^2-1)=-1$, where $\chi$ is the quadratic character of $\F_r$. Explicit character-sum substitutions, nonsquare twists and an elementary identity underlying elliptic $2$-isogenies reduce the associated weighted genus from $897$ to $861$. The degree-eleven proof uses symbolic elimination, not a finite search over characteristics. The accompanying source code specifies the exact certificates and distinguishes them from illustrative numerical checks.
\end{abstract}
\noindent\textbf{Keywords:} differential uniformity; patched monomials; quadratic characters; projective sublines; finite fields; character sums; norm forms.\\
\textbf{MSC 2020:} 11T06, 11T24, 11G20, 94A60.

\section{Introduction}
The differential uniformity of a function over a finite field measures the largest number of solutions of any nontrivial derivative equation. More precisely, for $F:E\to E$ put
\[
 \Delta_F(a,b)=\#\{x\in E:F(x+a)-F(x)=b\},\qquad
 \delta_F=\max_{a\in E^*,\,b\in E}\Delta_F(a,b).
\]
Functions with $\delta_F=1$ are called perfect nonlinear (PN), or planar, and those with $\delta_F=2$ are called almost perfect nonlinear (APN). Low differential uniformity is desirable in differential cryptanalysis and is also closely connected with finite-field equations and finite geometry. In odd characteristic the monomial $x^{p^k+1}$ is a natural starting point: its derivative is governed by a linearized polynomial. Multiplication by a factor depending on the quadratic character produces a less rigid family while retaining a useful algebraic description of its derivatives.

\medskip
A motivation for studying such character-patched monomials comes from the problem of constructing infinite families of APN functions, in particular the binomial permutations investigated by Budaghyan and Pal~\cite{BP}. Bartoli and St\u{a}nic\u{a}~\cite{BS} investigated this problem for several patched powers, disproving the proposed infinite APN family of patched squares and studying related cubic and $p^k+1$ powers. In particular, they considered the function
\begin{equation}\label{eq:F}
 F_u(x)=x^{(p^n-1)/2+p^k+1}+ux^{p^k+1}
       =(\eta(x)+u)x^{p^k+1},\qquad u\in\F_{p^n}\setminus\{\pm1\},
\end{equation}
where $p$ is odd, $1\le k<n$, and $\eta$ denotes the quadratic character of $\F_{p^n}$. With $d=\gcd(n,k)$, Question~8.8 of~\cite{BS} asks whether $\delta_{F_u}=p^d+1$ when $-1$ is not a $(p^k-1)$st power, or whether character restrictions can make the uniformity smaller. The condition on $-1$ is equivalent to $m=n/d$ being odd. The proposed value also appears in Theorem~6.2(1) of~\cite{BS}, under a sufficiently-large-$p^k$ hypothesis. The argument there does not fully account for the character filters and for the addition of contributions from disjoint derivative branches. In particular, a linearized equation with trivial kernel has a solution for every right-hand side, not zero solutions. Moreover, a large algebraic fiber in a mixed-character branch need not retain all its roots, and the other branches may contribute additional roots. These two effects make the proposed value a genuine question about the full derivative rather than an immediate consequence of an algebraic root count.

The family in~\eqref{eq:F} also belongs to the Wan--Lidl class $x^e h(x^{(Q-1)/\ell})$, for which Chen and Coulter~\cite{CC} obtained general differential-uniformity bounds. Here $Q=p^n$, $\ell=2$, $e=p^k+1$ and $h(X)=X+u$. Our use of the Gold exponent allows the derivative equations to be reduced to linearized and projective equations instead of being bounded solely by polynomial degrees.

The relevant algebraic root-counting problem has a substantial history. Bluher~\cite{Bluher} determined the possible numbers of roots of polynomials of the form $X^{q+1}+aX+b$ over finite fields; the explicit solutions of $X^{q+1}+X+a=0$ were subsequently investigated by Kim, Choe and Mesnager~\cite{KCM}. McGuire and Sheekey~\cite{MS} gave general matrix criteria for the numbers of roots of linearized and projective polynomials, including the case of projective degree two. Jia, Li, Sun and Yue~\cite{JLSY} studied $X^{p^k+1}-bX+b$ for $k\mid n$. Their abstract describes projective-group criteria for root counts, counts of the corresponding parameters, and irreducible factorizations in the cases with roots. The overlap with the unfiltered algebraic problem is direct: if $b\ne0$, the substitution $X=-bY$ in $X^{s+1}-X=b$ yields $Y^{s+1}-B_0Y+B_0=0$ with $B_0=-b^{-s}$. We therefore do not claim priority for the projective-group description or algebraic parameter criteria. In the setting considered here, the possible algebraic root counts $0,1,2,p^d+1$ and the total number of maximal-root parameters are established results. The scalar matrix criterion and small-root discriminant test used below are specializations of this earlier theory. We include direct proofs and a projective parametrization to prepare for the character restrictions, not as claims of priority for the unfiltered root-count theory. Our focus is the number of roots satisfying simultaneous quadratic-character conditions and the addition of contributions from all derivative branches.

Another related direction is the study of $x^2(1+u\eta(x))$ over fields of order $3$ modulo $4$ by Mesnager and Wu~\cite{MW}, who obtain differential and boomerang properties by character-sum methods. For $u\ne0$, that parameterization of the patched square is equivalent to $(\eta(x)+u)x^2$ by scaling the output and taking the reciprocal parameter. It provides useful context for our fixed-subfield analysis, but does not settle the full extension-field problem in~\eqref{eq:F}.

In this paper we approach Question~8.8 by combining elementary finite-field algebra, projective transformations and quadratic-character sums. Put $r=p^d$, $m=n/d$, and $h_r=\lfloor2\sqrt r\rfloor$, with $m\ge3$ odd throughout. Centering the derivative equation separates two linearized equations from two fibers of a common polynomial. We recover the projective subline description by a direct fixed-vector argument over finite fields. The subsequent character analysis uses norm forms on this subline to express the restrictions by three explicit character sums. The Frobenius orbits of the three special points $1,-1,\infty$ then give five types of fibers. This approach proves the general bound $\delta_{F_u}\le 2r+4$, gives explicit infinite families disproving the proposed equality in both directions, and yields stronger bounds outside sparse exceptional sets. In relative degree three, we determine the unique large fiber and prove the optimal leading term $r/4$ for non-subfield parameters, with an infinite family of exact uniformity $(r+13)/4$ in characteristic three. In particular, in relative degree three every parameter has uniformity strictly below $r+1$ once $r\ge23$, not only the fixed-subfield parameters. Cyclic projective configurations exclude the fully coincident orbit type in degrees $3,5,7$. For degree eleven we use an exact computer-assisted proof: symbolic elimination produces integer polynomials, and low-degree integral certificates give the contradiction in every odd characteristic. In degree nine we count the exceptional fibers and determine their effective character patterns, giving different bounds according to $r\bmod4$. We also obtain exact norm-incidence counts in degree five, a uniform asymptotic in degree seven, and an exact base-field norm-form count with fiberwise congruences.

For fixed-subfield parameters, we use a different but equally explicit reduction: a conic encodes four mixed candidates of a patched square, and expansion of eight quadratic-character conditions gives the six-solution count. Elementary substitutions, projective changes of variable and a character-sum identity corresponding to an elliptic $2$-isogeny give exact cancellations in the resulting signed sum. Grouping the character products under the two coordinate reflections and their exchange reduces the list to $54$ nonempty orbits. Exact cancellations in eight selected orbits reduce the initial weighted genus from $897$ to $861$, leading to an explicit sufficient condition for six solutions in a nondegenerate parameter layer. The required square-root estimates are standard Hasse--Weil--Serre bounds~\cite{Serre,Stichtenoth}; the degree-seven asymptotic also uses Lang--Weil~\cite{LW}. We make these inputs explicit rather than treating the analytic estimates as elementary. All algebraic cancellations, finite witnesses and integer certificates are described in a form that can be independently checked.

For clarity, Table~\ref{tab:bounds} summarizes the uniform upper bounds that will be proved. The bounds are not asserted to be exact except in the explicitly identified families. In particular, we do not assume the exclusion of a type V fiber together with a type II, III or IV fiber in relative degree nine.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Relative degree or parameter layer & Upper bound (also capped by $2r+4$) & Reference\\
\midrule
All odd $m$ & $2r+4$ & Thm.~\ref{thm:root}\\
$u\in\F_r$ & $6$ & Prop.~\ref{prop:subfield}\\
$m=3$ & $4+\min\{r+1,\lfloor(r+1+6h_r)/4\rfloor\}$ & Thm.~\ref{thm:cubic}\\
$m=5,7,11$ & $2+2\min\{r+1,\lfloor(r+1+(m-1)h_r)/2\rfloor\}$ & Cor.~\ref{cor:typesbound}\\
$m=9$, $r\equiv1\pmod4$ & $2+2\min\{r+1,\lfloor(r+1+8h_r)/2\rfloor\}$ & Thm.~\ref{thm:ninebound}\\
$m=9$, $r\equiv3\pmod4$ & $r+3+\min\{r+1,\lfloor(r+1+8h_r)/2\rfloor\}$ & Thm.~\ref{thm:ninebound}\\
\bottomrule
\end{tabular}
\caption{Proved uniform upper bounds for $\delta_{F_u}$.}\label{tab:bounds}
\end{table}

The paper is organized as follows. Section~\ref{sec:normal} develops the normalized derivative equations, proves the root-count theorem and counterexamples, and establishes the orbit classification and character bounds. Section~\ref{sec:cubic} treats relative degree three, including the exact infinite family and trace-zero parameters. Section~\ref{sec:config} studies cyclic configurations, counts the degree-nine exceptional fibers, and derives further norm-incidence formulas and sparsity estimates. Section~\ref{sec:six} proves the fixed-subfield six-solution criterion using explicit character-sum identities. The final section summarizes the results and open questions. The appendices give the integer elimination certificates and the verification protocol.

\section{Derivative equations and character-filtered root sets}\label{sec:normal}
\subsection{Notation and normalization}
Throughout the paper we use the following notation. Local variables in individual geometric calculations are specified separately.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}\toprule
Symbol & Meaning\\\midrule
$p,n,k,d$ & Odd prime, exponents $1\le k<n$, and $d=\gcd(n,k)$\\
$r,Q,s,m$ & $p^d,p^n,p^k,n/d$, respectively; $m$ odd\\
$K,E,\sigma$ & $\F_r,\F_Q$, and $x\mapsto x^s$ (order $m$)\\
$\chi,\eta$ & Quadratic characters of $K,E$, with value zero at zero\\
$\Tr_{E/K},\Nm_{E/K},\tr$ & Field trace, field norm, and ordinary matrix trace; field subscripts are omitted only when the extension is clear\\
$u,v,c,t,z$ & Parameter of $F_u$; normalized parameter, value and variables\\
$H_v,D,B(v,D)$ & Centered polynomial, fiber value, and its traceless matrix\\
$\Bset,\mathcal H,\mathcal C$ & Standard large-fiber set, norm incidence count, collision count\\
$h_r,a_r(C)$ & $\lfloor2\sqrt r\rfloor$, and $r+1-\#C(K)$ for a smooth projective curve\\
\bottomrule\end{tabular}
\caption{Global notation.}\label{tab:notation}
\end{table}
Since $m$ is odd, $\eta|_K=\chi$. Moreover, $-1$ is a $(s-1)$st power in $E$ exactly when $(Q-1)/(r-1)$ is even, so the hypothesis in Question~8.8 is equivalent to odd $m$.

For $a\in E^*$, put
\begin{equation}\label{eq:normal}
 t=x/a,\qquad v=\eta(a)u,\qquad c=b/(\eta(a)a^{s+1}),\qquad z=2t+1.
\end{equation}
The normalized derivative equation is
\begin{equation}\label{eq:deriv}
 (\eta(t+1)+v)(t+1)^{s+1}-(\eta(t)+v)t^{s+1}=c.
\end{equation}
Let $N_v(c)$ denote its number of roots. Both signs of $a$ occur, so
\begin{equation}\label{eq:max}
 \delta_{F_u}=\max_{v\in\{u,-u\},\ c\in E}N_v(c).
\end{equation}
The transformation $z=2t+1$ gives
\[
 (t+1)^{s+1}-t^{s+1}=(z^s+z)/2,\quad
 (t+1)^{s+1}+t^{s+1}=(z^{s+1}+1)/2.
\]
For $t\ne0,-1$, the resulting four equations are listed in Table~\ref{tab:branches}. At $t=0$ assign the root to the branch $++$; at $t=-1$ assign it to the same-sign branch with sign $\eta(-1)$. With these assignments the algebraic equations in the table remain valid at the boundary points, and no root is counted twice.
\begin{table}[htbp]\centering
\begin{tabular}{@{}cll@{}}\toprule
Branch $(\eta(t+1),\eta(t))$ & Equation & Algebraic root cap\\\midrule
$(+,+)$ & $(v+1)(z^s+z)=2c$ & $1$\\
$(-,-)$ & $(v-1)(z^s+z)=2c$ & $1$\\
$(+,-)$ & $H_v(z)=2c-1$ & $r+1$\\
$(-,+)$ & $H_v(-z)=-2c-1$ & $r+1$\\\bottomrule\end{tabular}
\caption{Centered branches, where $H_v(Z)=Z^{s+1}+v(Z^s+Z)$.}\label{tab:branches}
\end{table}
The linearized map $L(z)=z^s+z$ is a permutation of $E$: a nonzero kernel element would satisfy $z^\sigma=-z$, contrary to the odd order of $\sigma$. Its inverse is
\begin{equation}\label{eq:Linv}
 L^{-1}(y)=\frac12\sum_{j=0}^{m-1}(-1)^j y^{\sigma^j}.
\end{equation}
In particular, the two same-sign branches contribute at most two roots in total, including the boundary points.

\subsection{Projective descent}
Define $\Rset_v(D)=\{z\in E:H_v(z)=D\}$ and
\begin{equation}\label{eq:B}
 B(v,D)=\begin{pmatrix}-v&D\\1&v\end{pmatrix},\qquad B(v,D)^2=(D+v^2)I.
\end{equation}
When $D+v^2\ne0$, the equation is $z^\sigma=B(v,D)(z)$, where matrices act by fractional linear transformations. Its roots are exactly the projective fixed points of $S=B(v,D)\circ\sigma$. The point $\infty$ is not fixed. The singular case $D=-v^2$ is simply $(z+v)(z^s+v)=0$.
\begin{lemma}[Finite-field descent]\label{lem:descent}
Let $A\in\operatorname{GL}_j(E)$, and let $T$ be the semilinear map $x\mapsto A x^\sigma$ on $E^j$, where $\sigma$ generates $\operatorname{Gal}(E/K)$. If $T^m$ is a scalar map, then there is a basis of $E^j$ in which the induced projective action of $T$ is the coordinatewise action of $\sigma$. In particular, for $j=2$ its projective fixed points form a projective copy of $\PP^1(K)$.
\end{lemma}
\begin{proof}
Write $T^m=\lambda I$. Commuting $T$ and $T^m$ gives $\lambda^\sigma=\lambda$, so $\lambda\in K^*$. The norm $E^*\to K^*$ is onto, hence scaling $A$ by an element of norm $\lambda^{-1}$ reduces to $T^m=I$ without changing the projective action. For $a\in E$ and $x\in E^j$, the vector
\[
 W(a,x)=\sum_{i=0}^{m-1}T^i(ax)=\sum_{i=0}^{m-1}a^{\sigma^i}T^i(x)
\]
is fixed by $T$. If these vectors did not span $E^j$ over $E$, some nonzero $E$-linear functional $\ell$ would vanish on all of them. For each $x$ this would give $\sum_i \ell(T^i(x))a^{\sigma^i}=0$ for all $a\in E$. The functions $a\mapsto a^{\sigma^i}$ are linearly independent over $E$: their exponents, after reducing the Frobenius powers, are the distinct integers $1,r,\ldots,r^{m-1}$, and a nonzero polynomial of degree at most $r^{m-1}<|E|$ cannot vanish throughout $E$. Thus $\ell(x)=0$ for every $x$, a contradiction. Choose an $E$-basis from the fixed vectors $W(a,x)$. In this basis $T$ acts coordinatewise by $\sigma$, as required. This argument also applies when $p$ divides $m$.
\end{proof}
For the unfiltered root count, we use the following form of the established projective-polynomial criterion (cf.~\cite{Bluher,MS,KCM}). The self-contained proof fixes the particular semilinear coordinates needed in the rest of the paper.
\begin{theorem}\label{thm:root}
Every mixed algebraic fiber has $0,1,2$ or $r+1$ roots. A nonsingular fiber has $r+1$ roots if and only if
\begin{equation}\label{eq:scalar}
 B B^\sigma\cdots B^{\sigma^{m-1}}\sim I,
\end{equation}
where $\sim$ denotes projective equality. In that event its root set is $M(\PP^1(K))$ for some $M\in\PGL_2(E)$. In particular,
\begin{equation}\label{eq:genbound}
 \delta_{F_u}\leq2r+4.
\end{equation}
\end{theorem}
\begin{proof}
If three distinct fixed points exist, choose $M$ sending $0,1,\infty$ to these points. The semilinear transformation $M^{-1}SM$ fixes $0,1,\infty$, so its linear part is the identity. Hence it is $\sigma$, and all its fixed points form $\PP^1(K)$. Conversely, condition~\eqref{eq:scalar} says that $S^m=1$ projectively. Lemma~\ref{lem:descent} gives the required change of basis $M$ and therefore exactly $r+1$ fixed points. The singular case has at most two roots. Finally apply Table~\ref{tab:branches} and~\eqref{eq:max}.
\end{proof}
We call a fiber of size $r+1$ \emph{large}; this adjective refers to algebraic roots, before character filtering.
\begin{proposition}\label{prop:boundary}
A large fiber contains none of $1,-1,\infty$, and no two of these three points can be adjacent in an $S$-orbit.
\end{proposition}
\begin{proof}
The assertion for $\infty$ follows from $S(\infty)=-v$. Suppose $e\in\{1,-1\}$ is fixed. Then $B$ fixes $e$, and a change of coordinate over $K$ taking $e$ to infinity turns the nontrivial involution $B$ into $X\mapsto-X+b$. The $m$th iterate of the associated semilinear map has coefficient $(-1)^m=-1$, contradicting $S^m=1$. Also $S(e)=\infty$ or $S(\infty)=e$ would force $v=\pm1$. Finally $S(1)=-1$ or $S(-1)=1$ forces $D=-1$, in which case the two special points form a two-cycle, again impossible.
\end{proof}
The two-by-two matrix test in the following proposition is the odd-relative-degree form of the eigenvalue criterion in~\cite[Theorems 7--8]{MS}.
\begin{proposition}\label{prop:small}
For a nonsingular fiber set $M_0=B B^\sigma\cdots B^{\sigma^{m-1}}$ and $J=\tr(M_0)^2-4\det M_0$. Both the trace and determinant belong to $K$. If $M_0$ is nonscalar, the number of roots is one when $J=0$, two when $\chi(J)=1$, and zero when $\chi(J)=-1$.
\end{proposition}
\begin{proof}
The coefficients are invariant by cyclic permutation of the factors. Every fixed point of $S$ is fixed by $M_0=S^m$. The nonscalar projective transformation has respectively one, two or no $E$-rational fixed points according to the discriminant (squareness in $E$ agrees with squareness in $K$). In the two-point case, $S$ permutes them, and the oddness of $m$ prevents an interchange because $S^m$ fixes both. The single point is likewise fixed by $S$.
\end{proof}

\subsection{Standard large-fiber parameters and simultaneous fibers}
For $v\notin K$, set $h=v-v^{\sigma^{-1}}$. Thus $h^\sigma=v^\sigma-v$. The affine substitution $z=hX-v$ gives
\begin{equation}\label{eq:standard}
 H_v(hX-v)=h^{s+1}(X^{s+1}-X)-v^2.
\end{equation}
Define
\[
 \Bset=\{b\in E:\#\{X:X^{s+1}-X=b\}=r+1\}.
\]
The notation $b$ in this definition is local and is not the original derivative value. For $b\in\Bset$, the map $S_b(X)=b/(X^\sigma-1)$ has order $m$ in the semilinear sense and is conjugate to $\sigma$. In particular $b\ne0$.
For $b\ne0$, the substitution $X=-bY$ identifies $X^{s+1}-X=b$ with $Y^{s+1}-B_0Y+B_0=0$, where $B_0=-b^{-s}$. This is a bijective change of the nonzero parameter, so the cardinality in the next proposition is Bluher's maximal-root count~\cite[Theorem 5.6]{Bluher} (see also~\cite{KCM}). The quotient description is used here to keep track of marked Frobenius orbits, rather than to assert a new cardinality formula.
\begin{proposition}\label{prop:quotient}
There is a bijection
\begin{equation}\label{eq:quotient}
 \Bset\simeq(E\setminus K)/\PGL_2(K),\qquad |\Bset|=\frac{r^{m-1}-1}{r^2-1}.
\end{equation}
For each $v\notin K$, the large-fiber values form $h^{s+1}\Bset-v^2$. The two mixed branches are simultaneously large if and only if
\begin{equation}\label{eq:joint}
 b+b'=J(v):=\frac{2(v^2-1)}{h^{s+1}},\qquad b,b'\in\Bset.
\end{equation}
In this count $b\ne b'$.
\end{proposition}
\begin{proof}
For $\alpha\in E\setminus K$, the elements $\alpha,\alpha^\sigma,\alpha^{\sigma^{-1}}$ are distinct, since their orbit length is odd and at least three. There is a unique $M$ taking them respectively to $\infty,0,1$. The map $M\sigma M^{-1}$ sends $\infty$ to $0$ and $1$ to $\infty$, so is of the form $S_b$. Conversely a conjugating map for $S_b$ recovers this orbit of $\alpha=M^{-1}(\infty)$, and two choices differ by a projective transformation over $K$. A nonidentity projective transformation over $K$ cannot fix an element of degree at least three, so all orbits have size $r(r^2-1)$. The count and~\eqref{eq:joint} follow from~\eqref{eq:standard} and the two centered values $2c-1,-2c-1$. Equality $b=b'$ would give $c=0$ and $D=-1$, excluded by Proposition~\ref{prop:boundary}.
\end{proof}
This description also proves that the number of simultaneous-large values for a fixed $v$ is even: the involution $b\mapsto J(v)-b$ has no fixed point in the intersection.

\subsection{Subfield parameters and counterexamples to the proposed equality}
\begin{proposition}\label{prop:subfield}
If $u\in K\setminus\{\pm1\}$, then $\delta_{F_u}\leq6$.
\end{proposition}
\begin{proof}
For $v\in K$, the mixed equations reduce to $(z+ev)^{s+1}=v^2-1+2ec$, $e=\pm1$. Since $\gcd(s+1,Q-1)=2$ for odd $m$, each has at most two roots. The same-sign branches have at most two in total.
\end{proof}
\begin{proposition}\label{prop:notPN}
For every allowed parameter $u$, one has $\delta_{F_u}\geq2$.
\end{proposition}
\begin{proof}
An output Frobenius preserves uniformity and sends $(u,k)$ to $(u^{p^{n-k}},n-k)$. Thus assume $k\leq n/2$. Let $M=(Q-1)/2+s+1$. We have $4(s+1)<Q-1$: for $n=3$ this is immediate, and for $n\geq4$ use $Q\geq81$ and $s\leq\sqrt Q$. The standard power-sum identity (see~\cite{LN}) gives $\sum_x F_u(x)^2=0$ and
\[
 \sum_{x\in E}(F_u(x+1)-F_u(x))^2=2\binom{M}{Q-1-M}.
\]
Indeed, the three exponents of $F_u(x)^2$ are $2(s+1)$, $M+s+1=(Q-1)/2+2(s+1)$, and $2M=Q-1+2(s+1)$. The first two are strictly between $0$ and $Q-1$, and the third is strictly between $Q-1$ and $2(Q-1)$; none contributes a nonzero power sum. Translation by one gives the same vanishing for $F_u(x+1)^2$. In the cross product $F_u(x+1)F_u(x)$, all terms involving $u$ have positive exponents at most $M+s+1<Q-1$. In the remaining term $(x+1)^Mx^M$, the exponent $Q-1$ occurs only at the binomial index $Q-1-M$, which lies in $[0,M]$. Its power sum is $-1$ in $E$, and the prefactor $-2$ in the derivative square gives the displayed positive coefficient. Writing $h=(p-1)/2$, the digits of $M$ are $h+1$ at positions $0,k$ and $h$ elsewhere, while the complementary digits are $h-1,h$. Lucas' theorem shows that the binomial coefficient is congruent to $\binom{h+1}{h-1}^2\not\equiv0\pmod p$. A permutation derivative would have vanishing second power sum, a contradiction.
\end{proof}
\begin{theorem}\label{thm:counter}
The equality $\delta_{F_u}=r+1$ does not hold universally, in either direction. There exist infinite families with $\delta_{F_u}<r+1$ and infinite families with $\delta_{F_u}>r+1$, including families with $p^k$ unbounded.
\end{theorem}
\begin{proof}
For strict inequality below $r+1$, take $p=7$, $n=2j+1$, $k=2j$, $u=2$ for $j\geq1$. Then $r=7$ and Proposition~\ref{prop:subfield} gives $\delta\leq6<8$.

For the opposite inequality, let $E_0=\F_3(\alpha)$ with $\alpha^5+2\alpha^4+1=0$. With $k=1$ and $u=\alpha^2$, the derivative at $a=1$, $b=2+2\alpha^3$ has the seven roots given in Table~\ref{tab:witness}. The exact maximum is seven by direct enumeration of~\eqref{eq:max}. The modulus and roots are checked by polynomial arithmetic in the companion program. Embed $E_0$ in $\F_{3^{5\ell}}$ with $\ell$ odd, and set $k=5\ell-4$. Then $\gcd(5\ell,k)=1$, the new Frobenius restricts to $x\mapsto x^3$ on $E_0$, and all original quadratic characters are preserved because the extension has odd degree. Thus the seven roots persist, whereas $r+1=4$.
\end{proof}
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}llll@{}}\toprule
Field modulus & $u$ (code) & $b$ (code) & Roots (codes)\\\midrule
$X^5+2X^4+1$ over $\F_3$ & 9 & 56 & 7, 26, 83, 84, 127, 140, 149\\
$X^5+3X^4+6X^3+2X^2+5X+2$ over $\F_7$ & 2 & 9712 & 2455, 3578, 7991,\\
& & & 8411, 11193, 14703\\\bottomrule\end{tabular}
\caption{Explicit derivative witnesses for $k=1,a=1$. Codes represent $\sum_i a_i\alpha^i$ by $\sum_i a_ip^i$.}\label{tab:witness}
\end{table}
There are APN parameters in the odd-$m$ setting. For example, over $\F_{27}$ with modulus $X^3+2X^2+1$, take $k=1$, $u=\alpha^2+2\alpha$. For both normalized parameters $u,-u$, the counts of values of multiplicity $0,1,2$ are $(6,15,6)$, respectively. Thus $\delta=2$; Proposition~\ref{prop:notPN} rules out PN. The second row of Table~\ref{tab:witness} also proves that the fixed-subfield bound six is sharp, even for $r\equiv3\pmod4$. Odd-extension lifting gives $\delta=6$ for $p=7,n=5d,k=d,u=2,d\equiv1\pmod{10}$.

\subsection{Norm forms, orbit types and effective roots}\label{sec:orbit}
We first transport the three marked points to the projective subline and express their signs by norm forms. Their common or disjoint Frobenius orbits then determine how many independent character conditions remain.

For a large fiber choose $M\in\PGL_2(E)$ with $S=M\sigma M^{-1}$ and $\Rset_v(D)=M(\PP^1(K))$. Write $M([X:Y])=[\ell(X,Y):\ell_\infty(X,Y)]$ with independent linear forms. Let
\[
 \ell_-=\ell-\ell_\infty,\quad \ell_+=\ell+\ell_\infty,\qquad P_i=\Nm_{E/K}(\ell_i),\quad i\in\{-,+,\infty\}.
\]
The forms $P_i$ have degree $m$. Their square-free supports consist of the distinct Frobenius conjugates of $M^{-1}(1),M^{-1}(-1),M^{-1}(\infty)$, in the order $P_-,P_+,P_\infty$; all multiplicities are odd. None of these supports meets $\PP^1(K)$ by Proposition~\ref{prop:boundary}. For $z=M([X:Y])$ one has
\begin{equation}\label{eq:normchars}
 \eta(z-1)=\chi(P_-P_\infty),\quad \eta(z+1)=\chi(P_+P_\infty),\quad \eta(z^2-1)=\chi(P_-P_+).
\end{equation}
Here a character of an even-degree homogeneous form is well-defined on the projective line. The $S$-orbits $O_{-1},O_1,O_\infty$ of the three points determine whether two supports coincide. The subscripts on $P_-$ and $P_+$ refer to the expressions $z-1$ and $z+1$, respectively. Distinct orbits give disjoint supports. Define the five types in Table~\ref{tab:types}.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lll@{}}\toprule
Type & Coincidence of the three orbits & Effective-root upper bound\\\midrule
I & all distinct & $U_1$\\
II & $O_{-1}=O_1\ne O_\infty$ & $U_2$ or $0$\\
III & $O_{-1}=O_\infty\ne O_1$ & $U_2$ or $0$\\
IV & $O_1=O_\infty\ne O_{-1}$ & $U_2$ or $0$\\
V & all equal & $r+1$ or $0$\\\bottomrule
\end{tabular}
\caption{Orbit types and the possible effective contributions of a large fiber. Equalities in the middle column refer to orbits, not to the points themselves.}\label{tab:types}
\end{table}
Let
\begin{equation}\label{eq:U}
 U_1=\min\left\{r+1,\left\lfloor\frac{r+1+3(m-1)h_r}{4}\right\rfloor\right\},\quad
 U_2=\min\left\{r+1,\left\lfloor\frac{r+1+(m-1)h_r}{2}\right\rfloor\right\}.
\end{equation}
\begin{theorem}\label{thm:filter}
The bounds in Table~\ref{tab:types} hold for either mixed character condition. More precisely, a coincidence of two supports makes the corresponding product character in~\eqref{eq:normchars} constant. For distinct supports of degrees $l_i,l_j$, the character sum of their product is the negative Frobenius trace of a smooth double cover of genus $(l_i+l_j-2)/2$ over $K$, and has absolute value at most $(m-1)h_r$.
\end{theorem}
\begin{proof}
The norm forms are defined over $K$, and removing their repeated square factors preserves the character on the entire projective line because there are no zeros there. For distinct supports the square-free binary product has degree $l_i+l_j=2g+2$, with $g=(l_i+l_j-2)/2$. The projective quadratic-character sum is $\#C(K)-(r+1)$ for its hyperelliptic model of genus $g$. The standard Hasse--Weil--Serre character-sum bound (see~\cite{Serre,Stichtenoth}) gives $g h_r\le (m-1)h_r$. For clarity, write $A_z=\eta(z-1)$ and $B_z=\eta(z+1)$ in this paragraph only. They are nonzero on the large fiber. The indicator of the required pair $(a,b)$ is $(1+aA_z)(1+bB_z)/4$. Expanding it and using~\eqref{eq:normchars}, including $A_zB_z=\eta(z^2-1)$, gives the exact count
\begin{equation}\label{eq:signprojection}
 \frac14\bigl(r+1+a S_{-,\infty}+b S_{+,\infty}+ab S_{-,+}\bigr),
\end{equation}
where $S_{i,j}=\sum_{\PP^1(K)}\chi(P_iP_j)$. Multiplication by $\chi(2)$ translates these signs to $\eta(t),\eta(t+1)$. In type I all three sums are bounded as stated. In types II--IV one product character is constant, so the sign pair is either impossible or determined by a single nonconstant character. In type V both characters are constant. This proves the table.
\end{proof}
The exact orbit type can be checked without finding $M$. Write $M_j=B B^\sigma\cdots B^{\sigma^{j-1}}=(a_j,b_j;c_j,d_j)$. The three possible pairwise coincidences are equivalent respectively to the existence of $1\le j<m$ with
\begin{equation}\label{eq:orbitcriteria}
 b_j-a_j=d_j-c_j,\qquad d_j-c_j=0,\qquad d_j+c_j=0.
\end{equation}
This follows by applying $M_j$ to $-1$ or $1$, because these points lie in $K$. The relations have the expected transitivity. In particular they cannot hold for exactly two of the three pairs. If there is no type V fiber, then both mixed branches contribute at most $U_2$ (which is at least two and at least $U_1$), giving $\delta_{F_u}\le2+2U_2$.

\subsection{Counting the five types}
For $b\in\Bset$ let $z_i=S_b^i(\infty)$ and let $l_b$ be the length of this orbit. Thus $z_0=\infty,z_1=0,z_2=-b,z_{l_b-1}=1$. Define the two integers
\begin{align}
 \mathcal H&=\sum_{b\in\Bset}\#\{i:2\leq i\leq l_b-2,\ \Nm(z_i z_{i+1}/b)=1\},\label{eq:Hcount}\\
 \mathcal C&=\sum_{b\in\Bset}\#\{(i,j):2\leq i<j\leq l_b-2,\ z_i z_{i+1}=z_j z_{j+1}\}.\label{eq:Ccount}
\end{align}
A sum with an empty index range is zero.
\begin{theorem}\label{thm:counts}
Let $N_T$ count ordered pairs $(v,D)$ of a specified type $T$ with $v\ne\pm1$. Put $N=(Q-r)|\Bset|$. Then
\begin{equation}\label{eq:counts}
 \begin{split}
 N_{\mathrm V}&=2\mathcal C,\\
 N_{\mathrm{II}}=N_{\mathrm{III}}=N_{\mathrm{IV}}&=(r-1)\mathcal H-2\mathcal C,\\
 N_{\mathrm I}&=N-3(r-1)\mathcal H+4\mathcal C.
 \end{split}
\end{equation}
\end{theorem}
\begin{proof}
Under $z=hX-v$, the point $1$ is in the orbit of infinity if and only if $v=hz_i-1$ for some admissible $i$. The relation $h^\sigma=v^\sigma-v$ becomes
\[
 h^{s-1}=z_i/(z_i^\sigma-1)=z_i z_{i+1}/b.
\]
This has $r-1$ solutions exactly when the norm is one: in the cyclic group $E^*$, the map $h\mapsto h^{s-1}$ has kernel of order $r-1$ and its image is the norm-one subgroup. None yields $v\in K$ since then $h=0$; none yields $v=\pm1$. The norm count is therefore $(r-1)\mathcal H$. Two distinct positions for the points $1,-1$ require $h=2/(z_i-z_j)$ and $v=(z_i+z_j)/(z_i-z_j)$. Substitution in $h^\sigma=v^\sigma-v$ is equivalent to the product equality in~\eqref{eq:Ccount}. Interchanging the positions changes $v$ to $-v$ and gives exactly two ordered parameter--fiber pairs. (The norm-one condition follows automatically from this construction.) Conjugation by the projective permutations of $\{-,+,\infty\}$ over $K$ gives equal counts for the three pairs of orbits. These conjugates again have nonsingular traceless matrix representatives of form~\eqref{eq:B}: a zero lower-left entry would fix infinity and contradict odd-order semilinear descent, and the conditions on adjacent points force $v\ne\pm1$. Inclusion--exclusion yields~\eqref{eq:counts}.
\end{proof}

\section{Relative degree three: uniform bounds and zero traces}\label{sec:cubic}
\subsection{The unique large fiber and its character counts}
Suppose $m=3$ and $v\notin K$. Write $v_i=v^{\sigma^i}$ and define
\begin{equation}\label{eq:Dstar}
 D_*(v)=v_1v_2-v_0v_1-v_0v_2.
\end{equation}
\begin{lemma}\label{lem:unique}
The only large value of $H_v$ is $D_*(v)$. Two mixed branches cannot be simultaneously large.
\end{lemma}
\begin{proof}
If the fiber is large, the product $B_2 B_1 B_0$ is scalar (the reversed product is projectively the inverse). Hence $B_1B_0\sim B_2$, so its trace is zero. This says $D+D^\sigma=-2v_0v_1$. The three conjugate equations determine $D$ uniquely and give~\eqref{eq:Dstar}. Conversely $D_*+v^2=(v-v_1)(v-v_2)\ne0$, and substitution gives $B_1B_0=(v_1-v_0)B_2$. This proves the scalar condition. If both mixed values were large they would both equal $D_*$, so $c=0$ and $D_*=-1$, contradicting Proposition~\ref{prop:boundary}.
\end{proof}
For $m=3$ all special-point orbits have length three and cannot meet one another: adjacency is forbidden and a three-cycle cannot contain two nonadjacent points. Each of the three curves in Theorem~\ref{thm:filter} therefore has genus exactly two.
\begin{theorem}\label{thm:cubic}
If $m=3$, then for every $u\ne\pm1$,
\begin{equation}\label{eq:cubicupper}
 \delta_{F_u}\le4+\min\left\{r+1,\left\lfloor\frac{r+1+6h_r}{4}\right\rfloor\right\}.
\end{equation}
For $u\notin K$, one also has
\begin{equation}\label{eq:cubiclower}
 \delta_{F_u}\ge\left\lceil\frac{r+1-2h_r}{4}\right\rceil.
\end{equation}
In particular $\delta_{F_u}=r/4+O(\sqrt r)$ uniformly for non-subfield parameters. If $r\ge23$ then $\delta_{F_u}<r+1$ for every parameter.
\end{theorem}
\begin{proof}
At most one large mixed branch occurs, with contribution at most $U_1$, while the other mixed branch and two same-sign branches contribute at most four. If both are small, the bound six is covered by~\eqref{eq:cubicupper}. For the lower bound, on the unique large root set the total number of opposite-character points is $(r+1-S_{-,+})/2$, which is at least $(r+1-2h_r)/2$. Both mixed patterns on $\mathcal R_u(D_*(u))$ are directly accessible: the pattern $(\eta(t+1),\eta(t))=(+,-)$ occurs in the normalized row $v=u$, $c=(D_*+1)/2$, whereas the pattern $(-,+)$ occurs in the row $v=-u$, $c=-(D_*+1)/2$, because $H_{-u}(-z)=H_u(z)$. Here the normalized parameter $-u$ is realized by choosing a nonsquare difference direction $a$, whereas $u$ is realized by choosing a square direction. In the negative row the argument of the mixed equation is $-z$, but the variable whose character is tested is still $t=(z-1)/2$. Thus the same root set can be used for either pattern without any assumption on $\chi(-1)$. At least half the opposite-character points therefore give a lower bound. The upper bound is at most $r/4+3\sqrt r+17/4$. It is strictly smaller than $r+1$ for $r\ge25$ by direct comparison, and $r=23$ follows from $h_r=9$ in~\eqref{eq:cubicupper}.
\end{proof}
Consequently, if $\DU(p,n,k)=\max_{u\ne\pm1}\delta_{F_u}$, then $\DU(p,3d,k)/r\to1/4$ as $r\to\infty$ along admissible parameters. The leading coefficient is optimal. On square fields, the upper bound can be tightened by using $|S_{ij}|\le4\sqrt r-2$: each genus-two branch locus consists of two three-cycles, so Frobenius on the Jacobian's two-torsion has characteristic polynomial $(T^2+T+1)^2$ modulo two. Its trace is even, and it cannot attain a Hasse endpoint with polynomial $(T\mp\sqrt r)^4$.

\subsection{Exchange involutions and the trace-zero stratum}
The following refinements concern a special parameter layer, not all genus-two curves. We first identify the two possible exchanges of three-point branch orbits, then determine the scalar square class of the exchange. Only afterwards do we impose the three simultaneous exchange conditions. Set $x=v_0,y=v_1,z=v_2$ in this subsection, and put
\[
 \Delta=(y-x)(z-x)(y-z),\qquad N_e=\Nm(v+e),\qquad R_e=\Nm(D_*(v+e)),\quad e=\pm1.
\]
These quantities lie in $K^*$; the last nonvanishing follows from Proposition~\ref{prop:boundary} and $D_*(v+e)=D_*(v)-2ev-1$. Let $C_{e,\infty}$ denote the genus-two double cover defined by $P_eP_\infty$, where in this paragraph the index $e$ denotes the actual special point; in the notation of~\eqref{eq:normchars} use $P_-$ for $e=1$ and $P_+$ for $e=-1$.
\begin{proposition}\label{prop:exchange}
The two three-element branch orbits of $C_{e,\infty}$ admit a Frobenius-equivariant exchange involution on the projective base if and only if $\Delta^2=N_e^2$. If such an involution exists, its projective matrix square class is $\chi(R_e)$. In particular
\begin{equation}\label{eq:zerocond}
 \Delta^2=N_e^2,\quad\chi(R_e)=-1\quad\Longrightarrow\quad \sum_{z\in\Rset_v(D_*)}\eta(z-e)=0.
\end{equation}
\end{proposition}
\begin{proof}
Work in the $S$-coordinate. The orbits of infinity and $e$ are $(\infty,-x,-z)$ and $(e,w_e,h_e)$, respectively, where
\[
 w_e=(D_*(v)-ex)/(x+e),\qquad h_e=(D_*(v)^{\sigma^2}-ez)/(z+e).
\]
An equivariant exchange pairs the first orbit with a cyclic shift of the second. Three unordered pairs $\{a,b\}$ are exchanged by a common involution if and only if their symmetric-square points $[ab:a+b:1]$ are collinear (using homogeneous coordinates at infinity). For shifts $0,1,2$ the determinants are respectively
\[
 -2(x-z)(y+e),\quad
 \frac{(x-z)(\Delta+N_e)}{(x+e)(z+e)},\quad
 -\frac{(x-z)(\Delta-N_e)}{(x+e)(z+e)}.
\]
These give the claimed existence condition. The involution is defined over $K$ after descent because the pairing commutes with Frobenius. For the second and third shifts, respectively, the matrix-square scalars can be chosen as $(w_e+x)(w_e-h_e)$ and $(h_e+x)(h_e-e)$. The identities
\begin{align*}
 w_e+x&=(x-y)(x-z)/(x+e),\\
 w_e-h_e&=(x-z)D_*(v+e)^\sigma/((x+e)(z+e)),\\
 h_e+x&=(x-z)(y+e)/(z+e),\\
 h_e-e&=D_*(v+e)^{\sigma^2}/(z+e)
\end{align*}
and $\Nm(x-y)=-\Delta,\ \Nm(x-z)=\Delta$ give square class $\chi(R_e)$ in either case. Conjugation to the descended coordinate and rescaling the matrix do not change it.

For completeness, a base involution with matrix $J$ satisfying $J^2=\mu I$ acts on a square-free binary sextic $P$ by $P(J(X,Y))=\mu^3P(X,Y)$: compare at a fixed projective eigenline, which is not a branch point because all branch points are exchanged. If $\chi(\mu)=-1$, then $\chi(\mu^3)=-1$. Summing the identity over $\PP^1(K)$ and using the fact that $J$ permutes its points gives $\sum_{\PP^1(K)}\chi(P)=-\sum_{\PP^1(K)}\chi(P)$. The sum is an ordinary integer and hence is zero. This proves~\eqref{eq:zerocond}.
\end{proof}
A third exchange condition can also be expressed over $K$. The map $G(Z)=(Z+3)/(Z-1)$ exchanges $1,\infty$ and fixes $-1$. Conjugating the matrix $B(v,D_*)$ by $G$ gives the parameters
\begin{equation}\label{eq:Gtransform}
 \widetilde v=-\frac{D_*+2v+3}{D_*-2v-1},\qquad
 \widetilde D=\frac{-D_*-6v+9}{D_*-2v-1}=D_*(\widetilde v).
\end{equation}
The denominator is nonzero by Proposition~\ref{prop:boundary}; uniqueness is Lemma~\ref{lem:unique}. The identities
\[
 \Delta(\widetilde v)=\frac{64\Delta}{\Nm(D_*-2v-1)},\quad
 \widetilde v-1=-\frac{2(D_*+1)}{D_*-2v-1},\quad
 D_*(\widetilde v-1)=-4\frac{D_*(v-1)}{D_*(v+1)}
\]
follow by multiplying the three conjugate expressions. Also $z^2-1=8(G(z)+1)/(G(z)-1)^2$, so $S_{-,+}(v)=\chi(2)S_{+,\infty}(\widetilde v)$. Thus the third exchange exists if and only if $\Nm(D_*+1)^2=64\Delta^2$. If all three exchanges exist, their matrix-square classes $\epsilon_+,\epsilon_-,\epsilon_0$ satisfy
\begin{equation}\label{eq:producteps}
 \epsilon_+=\chi(R_+),\quad\epsilon_-=\chi(R_-),\qquad
 \epsilon_+\epsilon_-\epsilon_0=\chi(-1).
\end{equation}
In particular all three exchanges are nonsplit exactly when $\chi(-1)=-1$ and $\chi(R_+)=\chi(R_-)=-1$.
\begin{proposition}\label{prop:triple}
Write the minimal polynomial of $v$ as $X^3-aX^2+bX-c$. The three exchanges exist simultaneously precisely for the irreducible cubics in the following list:
\begin{equation}\label{eq:triplelist}
 \begin{array}{ll}
 c=-a,& (b,a^2)=(-5,-11)\ \text{or}\ (-9,-23);\\
 b=-1,& c=\pm1,\quad a^2-ca+6=0.
 \end{array}
\end{equation}
In particular there are at most $24$ elements $v$ in the triple-exchange stratum, uniformly in $r$. The nonsplit subclass is specified by~\eqref{eq:producteps} and the norm polynomial
\begin{equation}\label{eq:normR}
 R_e=b_e^3-4a_e b_e c_e+8c_e^2,
 \quad (a_e,b_e,c_e)=(a+3e,b+2ea+3,c+eb+a+e).
\end{equation}
\end{proposition}
\begin{proof}
Put $\mathfrak d=\Delta^2=\disc(X^3-aX^2+bX-c)$. Write $v_0=x,v_1=y,v_2=z$, so $D_*(x)=2yz-b$. The three numbers $xy,yz,zx$ have elementary symmetric functions $b,ac,c^2$. Hence, for any $h\in K$,
\begin{equation}\label{eq:cubicnormshift}
 \Nm(D_*+h)=(h-b)^3+2b(h-b)^2+4ac(h-b)+8c^2.
\end{equation}
In particular $H=\Nm(D_*+1)=(b+1)(b-1)^2+4ac(1-b)+8c^2$, and the case $h=0$ gives~\eqref{eq:normR} after translation by $e$.
The three exchange conditions are
\[
 \mathfrak d=(c+a+b+1)^2=(c+a-b-1)^2=H^2/64.
\]
Subtracting the two middle squares gives $(c+a)(b+1)=0$.
If $c=-a$, put $T=a^2$; then $b+1\ne0$ and the discriminant condition is
\begin{equation}\label{eq:corrF}
 F(T,b)=4T^2+(b^2-18b-27)T-4b^3-(b+1)^2=0.
\end{equation}
Since $H=(b+1)((b-1)^2+4T)$, the third condition gives $(b-1)^2+4T=\pm8$. Direct substitution yields the two identities
\begin{align*}
 4F\bigl((8-(b-1)^2)/4,b\bigr)&=-16(b+1)(b+9),\\
 4F\bigl((-8-(b-1)^2)/4,b\bigr)&=64(b+5).
\end{align*}
All the integer constants divided out are powers of two. Thus the two signs give exactly $(b,T)=(-9,-23),(-5,-11)$ respectively; conversely these pairs satisfy both conditions. No resultant is needed.
If $b=-1$, then $a+c\ne0$ and $H=8c(a+c)$. Hence $c^2=1$ and the discriminant condition is $7c^2+(a^3+5a)c-1=0$. Multiplication by $c$ and use of $c^2=1$ gives $(a+c)(a^2-ca+6)=0$. This proves~\eqref{eq:triplelist} in every odd characteristic. Each of the two layers gives at most four irreducible cubics, hence at most $24$ parameters in total.
\end{proof}
A single zero trace in the three-sum projection improves $6h_r$ in~\eqref{eq:cubicupper} to $4h_r$; two zero traces improve it to $2h_r$. These statements are for the relevant parameter and its negative; the reflection sends the two single-point traces to one another up to a sign, and preserves the product trace. The exchange criterion is sufficient for a zero trace but is not claimed to be necessary for all zero-trace curves.

\subsection{An infinite family with exact uniformity}
\begin{theorem}\label{thm:exactcubic}
Let $\alpha^3+\alpha^2+2\alpha+1=0$ over $\F_3$ and $u=\alpha+2$. For $p=3,n=3d,k=d$, $d\equiv1\pmod6$ and $d\ge7$,
\begin{equation}\label{eq:exactcubic}
 \delta_{F_u}=\frac{3^d+13}{4}.
\end{equation}
\end{theorem}
\begin{proof}
In the base field $\F_{27}$ with coefficient encoding as in Table~\ref{tab:witness}, $u$ has code $5$, $D_*$ has code $22$, and the large roots have codes $4,9,16,17$. Their $(\eta(z-1),\eta(z+1))$ pairs are $(-,+),(+,+),(-,-),(+,-)$, respectively. Thus all three genus-two traces vanish over the base field. More directly, the minimal polynomial of $u$ has coefficients $(a,b,c)=(2,1,1)$ over $\F_3$. This satisfies the first case of~\eqref{eq:triplelist} and~\eqref{eq:normR} gives $R_+=R_-=2$. For $d\equiv1\pmod6$ the three Frobenius conjugates of $u$ remain unchanged and these norm identities hold over $\F_{3^d}$. Both $2$ and $-1$ remain nonsquares because $d$ is odd. Proposition~\ref{prop:exchange} and~\eqref{eq:producteps} therefore give the simultaneous vanishing of all three traces over every such $K$, without using a Weil polynomial. The four patterns occur exactly $(r+1)/4$ times.

At the two large-fiber derivative values with codes $c_0=16,-c_0=23$ in the base field, the four contributions in the order $(++),(--),(+-),(-+)$ are $(1,1,1,1)$ and $(0,0,0,1)$ for both $v=u,-u$, respectively (the large branch is the third at $c_0$, the fourth at $-c_0$). The same-sign solutions over $\F_{27}$ solve the lifted equations because the new automorphism restricts to $x\mapsto x^3$ there, and uniqueness follows from~\eqref{eq:Linv}. For a nonsingular small mixed branch the coefficients of the three-step matrix are unchanged in the lift. It is nonscalar already over $\F_{27}$, and its projective fixed points lie in $\PP^1(\F_{27^2})$ by the quadratic eigenline equation. Since $[E:\F_{27}]=d$ is odd, $E\cap\F_{27^2}=\F_{27}$ in an algebraic closure. Thus no new candidate can occur. On each old candidate the lifted mixed equation agrees with its base-field equation, so neither roots nor nonroots among these candidates change. If the small fiber is singular its candidates are $-v$ and $(-v)^{\sigma^{-1}}$, also unchanged. Finally, $\eta_E|_{\F_{27}}=\eta_{\F_{27}}$ since $d$ is odd, so the filtering of all these candidates remains unchanged. The maximum among derivatives containing a large branch is therefore $(r+1)/4+3$. All other derivatives have at most six roots. For the stated $d$ the former exceeds six, proving the theorem.
\end{proof}

\section{Cyclic configurations and exceptional fibers}\label{sec:config}
\subsection{Collinearity and type V exclusion}
The argument proceeds in three steps. We translate a collision into collinearity of edge points, exclude equally spaced triples, and handle the remaining configurations of the specified lengths. The last step in degree eleven uses the exact integer certificate of Appendix~\ref{app:eleven}; no exclusion for arbitrary odd prime degree is assumed.

Use the representation~\eqref{eq:quotient}, let $\alpha_i=\alpha^{\sigma^i}$, and let $l=[K(\alpha):K]$. Thus $l\mid m$. The conjugating map for $S_b$ is
\[
 M(X)=\frac{\alpha_{-1}-\alpha_0}{\alpha_{-1}-\alpha_1}\frac{X-\alpha_1}{X-\alpha_0},\qquad z_i=M(\alpha_i).
\]
Define the edge points $P_i=[\alpha_i\alpha_{i+1}:\alpha_i+\alpha_{i+1}:1]$ in the projectivization of the symmetric square of a two-dimensional vector space. A simultaneous projective change of the $\alpha_i$ induces a projective change of the $P_i$. The collision $z_i z_{i+1}=z_j z_{j+1}$ is equivalent to
\begin{equation}\label{eq:collinear}
 \det\begin{pmatrix}
 \alpha_0\alpha_1&\alpha_0+\alpha_1&1\\
 \alpha_i\alpha_{i+1}&\alpha_i+\alpha_{i+1}&1\\
 \alpha_j\alpha_{j+1}&\alpha_j+\alpha_{j+1}&1
 \end{pmatrix}=0.
\end{equation}
Indeed, the product equality, after cancellation of the common normalization factor, means that the rational function $(X-\alpha_i)(X-\alpha_{i+1})/((X-\alpha_j)(X-\alpha_{j+1}))$ takes the same values at $\alpha_0,\alpha_1$. Subtract and divide by $\alpha_0-\alpha_1$ to obtain~\eqref{eq:collinear}. The three edges have disjoint endpoints: $i,j$ are in the admissible range in~\eqref{eq:Ccount}, and $j=i+1$ would force $z_i=z_{i+2}$.

A line $cX-aY-bZ=0$ containing the edge points of two disjoint pairs corresponds to the involution $J(t)=(at+b)/(ct-a)$ exchanging each pair. Its matrix is nonsingular, since a singular matrix of this form could only give pairs sharing an endpoint. Thus collinearity of three disjoint edges means a common involution exchanges their endpoints.
\begin{lemma}\label{lem:ap}
If $P_0,P_h,P_{2h}$ are distinct and collinear, then $\gcd(h,l)>1$.
\end{lemma}
\begin{proof}
The line containing $P_0,P_h,P_{2h}$ is stable under $\sigma^h$, since its image shares the two distinct points $P_h,P_{2h}$. If $\gcd(h,l)=1$, the line would contain every edge. The line is nonsingular in the involution correspondence: for $l\ge5$ there are two disjoint edges, and for $l=3$ the three edge points of three distinct projective points are not collinear (normalize the points to $\infty,0,1$). Thus the involution corresponding to the line would satisfy $J(\alpha_i)=\alpha_{i+1}$ for every $i$, and hence $\alpha_{i+2}=\alpha_i$, contradicting odd $l\ge3$.
\end{proof}
For type V the three cyclic edge gaps are at least two. Thus $l\ge7$; for $l=7$ the only gap multiset is $(2,2,3)$, excluded by Lemma~\ref{lem:ap}. For $l=9$, the possibilities are $(2,2,5),(2,3,4),(3,3,3)$, and the first is excluded by the same lemma.
\begin{proposition}\label{prop:nineconfig}
A type V fiber for $m=9$ must have all three cyclic gaps equal to three.
\end{proposition}
\begin{proof}
It remains to exclude $(2,3,4)$ and its reflected ordering. Rotate and, if necessary, reverse the cyclic labels so that $P_j,P_{j+2},P_{j+5}$ are collinear for every $j\pmod9$. Normalize the nine original points to $(\infty,0,1,A,B,C,D,G,H)$. The determinants for $j=0,4,7,8$ give
\[
 A=CD,\quad DG=BC,\quad GH=AB,\quad BC-BH-CH+H=0.
\]
Consequently $G=BC/D,H=D^2,B=D^2(C-1)/(C-D^2)$. All divisions are legitimate by distinctness. After these substitutions the determinants for $j=3,6$, up to nonzero factors, are
\[
 C^2+CD^3-CD^2-D^3=0,\qquad C^2-CD^3-CD^2+D^3=0.
\]
Adding gives $2C(C-D^2)=0$, contrary to $C\ne0,H$. The remaining gaps are therefore $(3,3,3)$.
\end{proof}
\begin{lemma}[Prime-degree descent]\label{lem:primedesc}
Let $l\ge5$ be an odd prime and let $\alpha\in\F_{r^l}\setminus K$. Normalize $(\alpha_0,\ldots,\alpha_{l-1})$ by a projectivity $M$ sending the first three entries to $\infty,0,1$, and put $H=M(\alpha_{l-1})$. If three distinct edge points are collinear, then $[K(H):K]=l$. In particular, no nonzero polynomial of degree less than $l$ over $K$ can vanish at $H$.
\end{lemma}
\begin{proof}
If $H\in K$, the projectivity $g=(M^\sigma)^{-1}M$ sends $\alpha_i$ to $\alpha_{i+1}$ for $i=0,1,2,l-1$: the first three identities follow from the normalization, and the last from $M^\sigma(\alpha_0)=H^\sigma=H$. Hence $g$ and $g^\sigma$ agree at $\alpha_0,\alpha_1,\alpha_2$ and are equal. Thus $g$ is defined over $K$ (normalize any nonzero matrix entry to one), and it cyclically permutes all the $\alpha_i$. Its projective order is $l$, since $g^l$ fixes at least three points and the orbit has length $l$. Over an algebraic closure, if $p\ne l$ we may normalize this orbit to $\alpha_j=\zeta^j$ with $\zeta$ of order $l$. Its edge points lie on the nonsingular conic $Y^2=(1+\zeta)^2XZ/\zeta$. If $p=l$, we may normalize to $\alpha_j=j$, with edge points on $Y^2-4XZ=Z^2$. In either case, no three distinct edge points are collinear. This property is invariant under the induced projective change of edge coordinates. Therefore $H\notin K$; the prime extension degree gives the assertion.
\end{proof}
\begin{theorem}\label{thm:noV}
Type V is absent for $m\in\{3,5,7,11\}$ in every odd characteristic. The assertion for $m=11$ is \emph{computer-assisted}, with an exact low-degree integer certificate specified in Appendix~\ref{app:eleven}. The assertions for $m=3,5,7$ require no computation.
\end{theorem}
\begin{proof}
The preceding argument covers $3,5,7$. For $m=11$, the initial elimination is computer-generated using symbolic determinants and resultants. The subsequent pseudo-division and content tracking consist of integer polynomial operations that can be checked by hand or independently replayed. No floating-point calculation or bounded-characteristic search enters this proof. More precisely, a common orbit must have length eleven, and after cyclic rotation and reversal the only non-equally spaced triples not already excluded by Lemma~\ref{lem:ap} have gaps $(2,3,6)$ or $(2,4,5)$. Appendix~\ref{app:eleven} proves the exclusion of both configurations. This argument depends on no bound on $r$.
\end{proof}
\begin{corollary}\label{cor:typesbound}
For $m\in\{5,7,11\}$ one has $\delta_{F_u}\le2+2U_2\le r+2(m-1)\sqrt r+3$.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:noV} and~\ref{thm:filter} to both mixed branches, including the case of small fibers. This corollary uses only the exclusions for the indicated degrees; it does not rely on the open general-prime-degree exclusion question. The degree-eleven instance inherits the computer-assisted step in Theorem~\ref{thm:noV}.
\end{proof}

\subsection{Relative degree nine: exact count and effective signs}\label{sec:nine}
\paragraph{Reduction to a cubic subfield.}
In this section let $E=\F_{r^9}$, $L=\F_{r^3}$, $K=\F_r$, and $\tau=\sigma|_L$. By Proposition~\ref{prop:nineconfig}, type V corresponds to $P_0,P_3,P_6$ collinear for an element $\alpha$ of degree nine. This line is fixed by $\sigma^3$, hence defined over $L$. By the disjoint-pair involution criterion, there is a unique nontrivial involution $J\in\PGL_2(L)$ such that $\alpha^\sigma=J(\alpha)$. Conversely, such an involution gives the three collinear edges. Uniqueness holds because a projective transformation over $L$ is determined by its effect on an element of degree three over $L$.

Let $M=JJ^\tau J^{\tau^2}$ and $T=J\sigma$. We have $T^3=M\sigma^3$ and $T^9=M^3$. A degree-nine fixed point of $T$ forces $M^3=1$ projectively and $M\ne1$. Conversely, if $M$ has projective order three, then $T^9=1$ and $T$ has exactly $r+1$ projective fixed points over $E$. The number in $\PP^1(L)$ is
\begin{equation}\label{eq:nu}
 \nu_r=\begin{cases}2&r\equiv1\pmod3,\\1&p=3,\\0&r\equiv2\pmod3.\end{cases}
\end{equation}
Indeed, in $L$ these points must be fixed by $M$, which has the indicated number of eigenlines. In the two-point case $T$ cannot interchange them since $T^3=M\sigma^3$ fixes them; in the one-point case it fixes the unique point. The fixed points outside $L$ have degree nine. If $\mathcal L_r$ counts such involutions $J$, the bijection~\eqref{eq:quotient} now gives
\begin{equation}\label{eq:C9reduce}
 \mathcal C_{r,9,\sigma}=\frac{(r+1-\nu_r)\mathcal L_r}{r^3-r}.
\end{equation}
There is one admissible collision for each such standard orbit, since the gaps must be three.

\paragraph{An elementary norm--trace count.}
Represent a nontrivial involution by $J=(a,b;c,-a)$, with $a^2+bc\ne0$. Direct matrix multiplication gives
\begin{equation}\label{eq:triplematrix}
 \tr(JJ^\tau J^{\tau^2})=\det\begin{pmatrix}a&b&c\\a^\tau&b^\tau&c^\tau\\a^{\tau^2}&b^{\tau^2}&c^{\tau^2}\end{pmatrix},\qquad
 \det(M)=-\Nm_{L/K}(a^2+bc).
\end{equation}
For $p\ne3$, projective order three is equivalent to $\tr(M)^2=\det M$. For $p=3$ the same equation must be supplemented by nonscalarity. In either case the trace is nonzero, so the three entries $a,b,c$ are linearly independent over $K$. In particular, normalize $a=1$, write $b=\beta\notin K$, and $c=\gamma=\gamma_0+\gamma_1\beta+\gamma_2\beta^2$. Let the minimal polynomial of $\beta$ be $f=X^3-A X^2+B X-C$ with discriminant $\Delta_\beta^2$, and set $q=1+\beta\gamma$. The trace-square equation becomes
\[
 \Nm(q)=-\gamma_2^2\Delta_\beta^2\ne0.
\]
The coefficient of $1$ in the $\beta$-basis expansion of $q$ is $1+C\gamma_2$. With $\lambda=C/(\beta f'(\beta))$, the equalities
\[
 \Tr\!\left(\frac{\beta^j}{f'(\beta)}\right)=\begin{cases}0&j=0,1,\\1&j=2\end{cases}
\]
follow by comparing the coefficient of $X^2$ in Lagrange interpolation of $X^j$ at the three conjugates of $\beta$. Since $C/\beta=\beta^2-A\beta+B$, this gives $\Tr(\lambda)=1$ and $\Tr(\lambda\beta)=\Tr(\lambda\beta^2)=0$. Thus $\Tr(\lambda q)=1+C\gamma_2$. Multiplying the three derivatives at the conjugates also gives $\Nm(\lambda)=-C^2/\Delta_\beta^2$. Hence $t=\lambda q$ satisfies $\Nm(t)=(\Tr(t)-1)^2\ne0$. The substitution $w=t/(\Tr(t)-1)$ is a bijection with the equation
\begin{equation}\label{eq:normtrace}
 \Nm(w)-\Tr(w)+1=0,
\end{equation}
its inverse being $t=w/\Nm(w)$. The equation is independent of $\beta$.

To count its solutions, for $p\ne3$ let $\lambda_1,\lambda_2$ be the roots of $X^2-X+1$. Expanding products over the three conjugates gives
\[
 \lambda_2\Nm(w-\lambda_1)-\lambda_1\Nm(w-\lambda_2)
 =(\lambda_2-\lambda_1)(\Nm(w)-\Tr(w)+1).
\]
If $r\equiv1\pmod3$, the roots belong to $K$ and the substitution $(w-\lambda_1)/(w-\lambda_2)$ identifies~\eqref{eq:normtrace} with a norm fiber of size $r^2+r+1$. The value corresponding to infinity is one and is not in this fiber. If $r\equiv2\pmod3$, the roots lie in $\F_{r^2}$ and are conjugate. The same substitution identifies $\PP^1(L)$ with the norm-one group in $\F_{r^6}^*$ of order $r^3+1$. The norm to $\F_{r^2}$ maps this group onto the group of order $r+1$; the required fiber has size $r^2-r+1$ and again excludes the image of infinity.

For $p=3$, $w=-1$ is a solution, while for $w\ne-1$ the equation is equivalent to $\Tr(1/(w+1))=1$. Thus there are $r^2+1$ solutions. We now remove the scalar case by an explicit calculation. Write $x=\beta,y=\beta^\tau,z=\beta^{\tau^2}$, so $A=x+y+z$ and $C=xyz$. If $M$ is scalar then $J J^\tau$ is proportional to $J^{\tau^2}$ and has trace zero, i.e.
\[
 2+\beta\gamma^\tau+\beta^\tau\gamma=0.
\]
Dividing by $\beta\beta^\tau$ gives a linearized equation for $\gamma/\beta$ with the invertible map $X\mapsto X+X^\tau$. Its unique solution is $\gamma=(2\beta-A)\beta/C$: substituting gives $2+2xy(x+y-A)/C=0$. For this solution $1+x\gamma=x(x-y)(x-z)/(C)$ in characteristic three, which is nonzero (equivalently $1+\beta\gamma=\beta f'(\beta)/C$). Direct multiplication gives
\[
 J J^\tau=\frac{y-x}{z}J^{\tau^2}.
\]
Consequently it really is the scalar case. It corresponds to $t=1$ and $w=-1$ since $q=\beta f'(\beta)/C$. Removing this one solution leaves $r^2$ for each $\beta$.
\begin{theorem}\label{thm:C9}
For all odd $r$ and all allowed generators $\sigma$ in relative degree nine,
\begin{equation}\label{eq:C9}
 \mathcal C_{r,9,\sigma}=r^3-\vartheta_r,
 \quad \vartheta_r=\begin{cases}1&r\equiv1\pmod3,\\0&p=3,\\-1&r\equiv2\pmod3.\end{cases}
\end{equation}
Consequently the number of ordered type V parameter--fiber pairs is $2(r^3-\vartheta_r)$.
\end{theorem}
\begin{proof}
There are $r^3-r$ choices of $\beta$. The preceding counts give $\mathcal L_r=(r^3-r)(r^2+r+1)$, $(r^3-r)r^2$, or $(r^3-r)(r^2-r+1)$ respectively. Substitute in~\eqref{eq:C9reduce}; then apply Theorem~\ref{thm:counts}.
\end{proof}
For instance the values of $\mathcal C$ at $r=3,5,7,9$ are $27,126,342,729$. The companion matrix-count program verifies these without enumerating all elements of $\F_{r^9}$.

\paragraph{Rigid character filtering.}
Let $m=9$ and let a fiber be of type V. By Proposition~\ref{prop:nineconfig}, $S^3=R\sigma^3$ where $R$ cycles $\{\infty,1,-1\}$ and is necessarily one of the two matrices
\begin{equation}\label{eq:R9}
 R_+=\begin{pmatrix}1&-3\\1&1\end{pmatrix},\qquad
 R_-=\begin{pmatrix}1&3\\-1&1\end{pmatrix}.
\end{equation}
\begin{lemma}\label{lem:rigid}
Every root $z$ of a type V fiber satisfies
\begin{equation}\label{eq:rigid}
 \eta(z-1)=\chi(2),\qquad \eta(z+1)=\chi(-2).
\end{equation}
Thus $\eta((z-1)/2)=1$ and $\eta((z+1)/2)=\chi(-1)$.
\end{lemma}
\begin{proof}
As $S^3(z)=z$, both characters are invariant under $z\mapsto R(z)$, because $R$ is over $K$ and $\eta$ is Frobenius invariant. For $R_+$, $R_+(z)-1=-4/(z+1)$ and $R_+(z)+1=2(z-1)/(z+1)$. If $a=\eta(z-1),b=\eta(z+1)$, then $a=\chi(-1)b$, $b=\chi(2)ab$, giving~\eqref{eq:rigid}. For $R_-$, use $R_-(z)-1=2(z+1)/(1-z)$ and $R_-(z)+1=4/(1-z)$ to obtain the same solution. Proposition~\ref{prop:boundary} ensures all character values are nonzero.
\end{proof}
\begin{theorem}\label{thm:ninebound}
For $m=9$, write $U_2$ as in~\eqref{eq:U}. Then
\begin{equation}\label{eq:ninebounds}
 \begin{array}{ll}
 r\equiv1\pmod4:&\delta_{F_u}\le2+2U_2\le r+16\sqrt r+3,\\
 r\equiv3\pmod4:&\delta_{F_u}\le r+3+U_2\le\tfrac32r+8\sqrt r+\tfrac72.
 \end{array}
\end{equation}
Moreover for $r\equiv3\pmod4$, $\DU(p,9d,k)\ge r+1$ for every allowed $k$.
\end{theorem}
\begin{proof}
When $\chi(-1)=1$, a type V fiber has exclusively same-sign roots, and reflection $z\mapsto-z$ preserves the same-sign property. Thus type V contributes zero in either mixed branch, proving the first bound. When $\chi(-1)=-1$, all type V roots have $(\eta(t+1),\eta(t))=(-,+)$. The positive mixed branch cannot use such a fiber. The negative branch, which uses a reflected $H_v$ fiber, retains every root of a type V fiber because $t\mapsto-1-t$ preserves the opposite-sign patterns in this characteristic layer. Hence the effective contributions of the two branches are bounded respectively by $U_2$ and $r+1$, without any assumption on simultaneous algebraic fibers. This proves the second bound. Theorem~\ref{thm:C9} ensures a type V fiber exists, and choosing the corresponding negative mixed derivative value retains $r+1$ roots. This gives the lower bound for the maximum over parameters.
\end{proof}

\paragraph{Joint fibers and the remaining obstruction.}
Theorem~\ref{thm:ninebound} is unconditional under its stated hypotheses. It uses effective roots, not a conjectural exclusion of joint orbit types. The following reduction addresses only the possible improvement of that theorem and is not used to prove it. We record a reduction useful for the unresolved improvement in the $r\equiv3\pmod4$ layer. Suppose a type V matrix has $B_0B_1B_2\sim R$ with $R$ as in~\eqref{eq:R9} and $B_i=B^{\sigma^i}$. Since $S$ commutes with $S^3$, one obtains
\begin{equation}\label{eq:Bconj}
 B^{\sigma^{3j}}\sim R^{-j}B R^j,\qquad j=0,1,2.
\end{equation}
For the other mixed value $D'=-2-D$, apply the linear map $\mathscr L:(a,b;c,-a)\mapsto(a,-b-2c;c,-a)$ to each conjugate. Its nine-step scalar condition reduces to
\begin{equation}\label{eq:jointnorm}
 \prod_{j=0}^{2}\prod_{i=0}^{2}\mathscr L(R^{-j}B_iR^j)\sim I,\qquad B_2\sim B_1B_0R,
\end{equation}
with nonzero determinants and ordered factors. For $R_+$ and $w=v^\sigma$, the trace-zero condition on $B_1B_0R$ yields
\[
 D^\sigma=\frac{D(w-1)-2vw-3v+3w}{v+1}.
\]
Set $C=( -w(v+1),D(w-1)-2vw-3v+3w;v+1,w(v+1))$ and $G=CBR_+$. These are projectively $B_1,B_2$. If $M'_j=(a_j,b_j;c_j,d_j)$ denotes the $j$-step product for the second fiber (using representatives $\mathscr L(B),\mathscr L(C),\mathscr L(G)$), four directed overlaps are ruled out by
\begin{align}
 -a_2+b_2+c_2-d_2&=-4(v+1)(vw-1),\\
 a_3-c_3&=2(v+1)^2(w-1)(G_{11}-G_{21}),\\
 a_3+b_3+c_3+d_3&=2(D+1)(v+1)(G_{12}+G_{21}),\\
 d_3-c_3&=8(v-1)(v+1)^2(v-w)(w+1).
\end{align}
All factors on the right are nonzero: $v,w\ne\pm1$, $v\ne w$, $D_i\ne-1$, and $vw=1$ would imply $v^{\sigma^2}=v$ and hence $v\in K$. Reflection treats $R_-$. This excludes $S'^2(-1)=1$, $S'^3(\infty)=1$, $S'^3(1)=-1$, $S'^3(-1)=\infty$, where $S'$ is the other semilinear map. The remaining directed overlaps of distance at most four are not excluded here. Computations for small $r$ support the absence of a joint type V and type II--IV fiber, but do not prove it; we therefore use only~\eqref{eq:ninebounds}. If the stronger joint exclusion were established, the $r\equiv3\pmod4$ bound would improve to $r+3+U_1=5r/4+O(\sqrt r)$.

\subsection{Norm incidences in degrees five and seven}\label{sec:count}
\paragraph{Norms of conjugate differences.}
For $\alpha\in E\setminus K$ write $D_j(\alpha)=\Nm(\alpha^{\sigma^j}-\alpha)$ (the symbol $D_j$ is local to this subsection). Since $m$ is odd, $D_{-j}=-D_j$. With the conjugating map of Section~\ref{sec:config}, taking norms gives, for the finite nonzero orbit elements,
\begin{equation}\label{eq:normdiff}
 \Nm(z_j)=\frac{D_1}{D_2}\frac{D_{j-1}}{D_j},\quad
 \Nm(b)=-\left(\frac{D_1}{D_2}\right)^2,
 \qquad \Nm(z_jz_{j+1}/b)=-\frac{D_{j-1}}{D_{j+1}}.
\end{equation}
In particular $\eta(-b)=1$ for $b\in\Bset$, and the norm incidence in~\eqref{eq:Hcount} is precisely $D_{j-1}=-D_{j+1}$. Thus the simultaneous-large condition~\eqref{eq:joint} entails two square restrictions, namely
\[
 \eta(-(v^2-1+2c))=\eta(-(v^2-1-2c))=1.
\]
These restrictions alone are not sufficient for a joint large fiber.

\paragraph{A fixed elliptic curve in relative degree five.}
For $m=5$ the two admissible indices both give $D_1=D_2$. Normalize the five points to $(\infty,0,1,a,b)$. The ratio $D_1/D_2$ is the ratio of the products of the five oriented pair determinants; it is projectively invariant. Consequently the norm condition becomes
\[
 (a-1)(a-b)=ab(b-1),\quad\text{or}\quad a^2-ab^2-a+b=0.
\]
The substitution $Y=2a-b^2-1$ gives the quartic model
\begin{equation}\label{eq:E5}
 E_5:\quad Y^2=b^4+2b^2-4b+1.
\end{equation}
For the proof, a simpler model is obtained by multiplying the equation $a^2-ab^2-a+b=0$ by $a$ and setting $x=a$, $y=ab$:
\begin{equation}\label{eq:E5cubic}
 y^2-y=x^3-x^2.
\end{equation}
The inverse is $a=x,b=y/x$ wherever $x\ne0$. Thus the quartic and cubic have the same smooth projective model when nonsingular. The cubic's point at infinity is smooth. An affine singular point must have $2y=1$ and $x(3x-2)=0$. The value $x=0$ is impossible; in characteristic three there is no other value, and otherwise $x=2/3$ gives $-1/4=-4/27$, hence $p=11$. This avoids the quartic discriminant altogether. In characteristic eleven the unique singular point is $(x,y)=(8,6)$, corresponding to $(a,b)=(8,9)$. Let $E_5$ denote the smooth projective curve for $p\ne11$.
\begin{theorem}\label{thm:H5}
For $m=5$,
\begin{equation}\label{eq:H5}
 \mathcal H_{r,5,\sigma}=\begin{cases}2\#E_5(K)=2(r+1-a_r(E_5)),&p\ne11,\\2r,&p=11.\end{cases}
\end{equation}
The count does not depend on the chosen generator $\sigma$.
\end{theorem}
\begin{proof}
The cyclic shift of the five normalized points induces the order-five transformation
\[
 \rho(a,b)=\left(\frac{a(b-1)}{(a-1)b},\frac a{a-1}\right).
\]
It preserves the equation. The Frobenius constraint on the configurations is $(a^\sigma,b^\sigma)=\rho(a,b)$. Conversely, write the normalized points as $X_0,\ldots,X_4$, and let $N$ normalize the cyclic shift $(X_1,\ldots,X_4,X_0)$. The constraint means $X_i^\sigma=N(X_{i+1})$ for all indices. The semilinear map $N^{-1}\sigma$ therefore cycles the five points; its fifth power is projective linear and fixes all five points, so is the identity. Lemma~\ref{lem:descent} conjugates it to $\sigma$ and recovers the five conjugates of an element of degree five, uniquely up to $\PGL_2(K)$. The same argument works for any odd cycle of at least three distinct points. If $\sigma$ is the $j$th power of $r$-Frobenius, the constraint is equivalent to $\operatorname{Frob}_r(P)=\rho^{j^{-1}}(P)$, where the exponent is taken modulo five.

For $p\ne11$, use the group law on the cubic~\eqref{eq:E5cubic}, with its point at infinity as origin. The cyclic shift is precisely translation by $P_0=(1,1)$. To verify this without using the classification of elliptic automorphisms, let $(x',y')$ be the image of $(x,y)$ under $\rho$ on the nondegenerate open set. Directly from the formula for $\rho$,
\[
 x'=\frac{x(y-x)}{(x-1)y},\qquad y'=\frac{xx'}{x-1}.
\]
The line through $(x,y)$ and $P_0$ has slope $\ell=(y-1)/(x-1)=x^2/y$, by the cubic equation. The chord addition formula on~\eqref{eq:E5cubic} gives $(x',y')=(\ell^2-x,-\ell(x'-1))$: these expressions agree with the displayed rational functions by $y^2-y=x^2(x-1)$. Hence $\rho$ is translation by $P_0$. As $\rho^5=1$ and $P_0\ne O$, the point $P_0$ has order five.

The equation $\operatorname{Frob}_r(P)-P=j^{-1}P_0$ has exactly $\#E_5(K)$ geometric solutions. Indeed, the morphism on the left is nonconstant (otherwise Frobenius would fix all geometric points) and hence is onto the projective curve. Any two solutions differ by a point of $E_5(K)$. Iteration shows that every solution is defined over $\F_{r^5}$. The only points excluded from the cubic model are $O,(0,0),(0,1),(1,0),(1,1)$: for $x\ne0,1$ the inverse $a=x,b=y/x$ is defined, and the original equation excludes $b=0,1,a$. Conversely these five points are boundary points. They are $K$-rational, so none can satisfy the twisted equation with a nonzero right-hand side. This proves the asserted count using just the ordinary elliptic group law and surjectivity of a nonconstant morphism of projective curves.

For $p=11$, write $a=8+U$, $b=9+V$. The full equation modulo eleven becomes
\[
 (U+V)(U+3V)-UV^2=0.
\]
It has the rational parameter $t=U/V$ with
\[
 U=(t+1)(t+3),\qquad V=(t+1)(t+3)/t.
\]
The two parameters $-1,-3$ correspond to the node; all other nonboundary points have a unique parameter. Substituting in $\rho$ gives
\[
 \rho(t)=\frac{4t+2}{3t+5},\qquad
 \frac{\rho(t)+1}{\rho(t)+3}=9\frac{t+1}{t+3}\quad\text{in characteristic eleven}.
\]
Thus with $z_0=(t+1)/(t+3)$ the twisted condition is simply $z_0^\sigma=9z_0$ on the projective line. Since $9$ has multiplicative order five, its norm to $K$ is one. The equation has exactly $r-1$ nonzero finite solutions (the kernel of $z\mapsto z^{s-1}$ has size $r-1$ and its image is the norm-one group), in addition to $0,\infty$. The latter two are identified at the node, so there are $r$ solutions after identification. The five boundary parameters are $7,2,\infty,5,0$ in the $t$-coordinate; direct substitution shows that $\rho$ cycles them in that order. Being $K$-rational they give no twisted solutions. This elementary multiplicative-group count handles characteristic eleven without a general normalization theorem. Finally each counted configuration contributes two incidences, proving~\eqref{eq:H5}.
\end{proof}
Because $\mathcal C=0$ for $m=5$, Theorem~\ref{thm:counts} gives $N_{\mathrm{II}}=N_{\mathrm{III}}=N_{\mathrm{IV}}=(r-1)\mathcal H$ and $N_{\mathrm I}=(r^5-r)(r^2+1)-3(r-1)\mathcal H$. In particular $N_{\ne\mathrm I}=O(r^2)$.

\paragraph{Relative degree seven and a geometric asymptotic.}
For $m=7$ the two distinct conditions are $D_1=-D_3$ and $D_2=D_3$, each counted twice. Normalize $(\infty,0,1,A,B,C,D)$. Products of the oriented determinants give
\begin{align*}
 \Pi_1&=(A-1)(A-B)(B-C)(C-D),\\
 \Pi_2&=AD(A-C)(B-1)(B-D),\\
 \Pi_3&=BC(A-D)(C-1)(D-1).
\end{align*}
Let $V_1,V_2$ be the nondegenerate parts of $\Pi_1+\Pi_3=0$ and $\Pi_2-\Pi_3=0$ respectively. The cyclic shift is $\rho(A,B,C,D)=(G_A(B),G_A(C),G_A(D),A/(A-1))$ with $G_A(X)=A(X-1)/((A-1)X)$. It preserves both equations, and $\rho^7=1$. Let $N_i(r,\sigma)$ denote their twisted Frobenius counts with constraint $P^\sigma=\rho(P)$. Then $\mathcal H=2(N_1+N_2)$ by descent as above.

For the asymptotic count, we need geometric irreducibility of each threefold. We establish it by treating one coordinate as a quadratic unknown. Its discriminant is a square-free quartic in a second coordinate over the rational function field of the two remaining coordinates. The following verification uses only quadratic equations. Work over an algebraically closed constant field of odd characteristic. For $V_1$ put $U=(A-1)(C-D)$ and $V=C(A-D)(C-1)(D-1)$. Its equation is
\[
 UB^2-(U(A+C)+V)B+UAC=0.
\]
After the substitution $Y=2UB-U(A+C)-V$, the discriminant quartic is $G_1=(U(A+C)+V)^2-4U^2AC$. To see that it has four distinct roots in $D$ for generic $A,C$, adjoin $a,c$ with $a^2=A,c^2=C$. Then
\[
 G_1=\bigl(V+U(a+c)^2\bigr)\bigl(V+U(a-c)^2\bigr).
\]
The difference of the two quadratics is $4acU$. A common root would be $D=C$, but $V(C)=C(A-C)(C-1)^2\ne0$ in the function field. Both quadratics have nonzero leading coefficient $-C(C-1)$. At $a=0$ each specializes to
\[
 C\bigl(-(C-1)D^2+CD-C\bigr),
\]
whose inner quadratic has discriminant $C(4-3C)\ne0$ in every odd characteristic, including three. Thus both generic quadratics are separable and have disjoint roots.

For $V_2$, put $U'=D(B-1)(B-D)$ and $k_0=B(D-1)$, so $V'=k_0C(C-1)$. Its equation is $U'A^2-(U'C+V')A+V'D=0$. Write $q_0=U'/k_0$, a nonconstant rational function of $B$ over the field of rational functions in $D$. Thus $q_0,D$ are algebraically independent. Its discriminant is
\[
 G_2=k_0^2 C\bigl(C(C-1+q_0)^2-4q_0D(C-1)\bigr).
\]
The factor in parentheses has nonzero constant term $4q_0D$. At $q_0=1$ it becomes $C^3-4DC+4D$, which has no repeated root over the field of rational functions in $D$: in characteristic three the derivative is $-4D$; otherwise a common root with the derivative would give $D=3C^2/4$ and $C^2(3-2C)=0$, incompatible with transcendental $D$. This proves generic square-freeness of $G_2$ in $C$.

Both quartics therefore have degree four and are square-free over their respective function fields, in all odd characteristics. Neither discriminant is a square in its rational function field. The two monic quadratic equations (after division by $U,U'$, respectively) are irreducible there, and $U,U'$ are invertible on the nondegenerate configuration spaces. Consequently their open coordinate rings are domains after extension to an algebraic closure: adjoining a root of an irreducible monic polynomial gives a domain, and localization preserves this property. The two threefolds are geometrically irreducible and their generic fibers have genus one. This argument avoids large expanded discriminant polynomials.
\begin{theorem}\label{thm:H7}
For relative degree seven, uniformly in the odd characteristic and the chosen generator,
\begin{equation}\label{eq:H7}
 \mathcal H_{r,7,\sigma}=4r^3+O(r^{5/2}),\qquad N_{\ne\mathrm I}=12r^4+O(r^{7/2}).
\end{equation}
\end{theorem}
\begin{proof}
We detail why the error can be taken uniformly. Realize each nondegenerate $V_i$ as a closed affine model by adjoining an inverse of the product of all coordinates, their differences from one, and their pairwise differences. On this open set $\rho$ and all its powers are regular maps; their rational expressions have fixed degrees, with denominators dividing powers of the inverted product. Over $K$ use restriction of scalars from $\F_{r^7}$: express the coordinates in a $K$-basis of this extension, and impose the defining equations of $V_i$ together with $P^\sigma=\rho(P)$ by equating coefficients. Multiplication in the extension has degree two in these coordinates and $\sigma$ is $K$-linear. Thus both the ambient dimension and the degrees and number of equations are bounded independently of $r,p,\sigma$. For each field coordinate written $\sum_j e_jt_j$ in a $K$-basis, make the linear change $X_i=\sum_j e_j^{\sigma^i}t_j$ over an algebraic closure. Its matrix is invertible by the independence of the Frobenius powers used in Lemma~\ref{lem:descent}. Thus the coordinates become seven conjugate copies. The constraint links them by powers of $\rho$, and $\rho^7=1$ identifies this model with the graph $P\mapsto(P,\rho(P),\ldots,\rho^6(P))$, with the copies reordered according to the generator. In particular it is geometrically irreducible of dimension three. The uniform bounded-degree form of Lang--Weil~\cite{LW} now gives $N_i=r^3+O(r^{5/2})$, with a constant independent of the odd characteristic and generator. The identity for $N_{\ne\mathrm I}$ follows from~\eqref{eq:counts} and $\mathcal C=0$.
\end{proof}
Theorem~\ref{thm:H7} holds for every allowed generator, with a uniform error term. It does not require equality of the exact counts for different generators. The genus-one fibrations above are geometric; their chosen two-dimensional bases need not be preserved by cyclic descent. We next give an exact count over the fixed field, without asserting an unproved equality with an untwisted two-dimensional fiber count.

\paragraph{Exact base-field counting and congruences in degree seven.}
Let $W=\ker\Tr_{E/K}$, where here $E=\F_{r^7}$. The map $\alpha\mapsto x=\alpha^\sigma-\alpha$ has kernel $K$ and image $W$, by the rank--nullity theorem and surjectivity of the field trace. This holds also in characteristic seven. Put
\[
 L_j(x)=\sum_{h=0}^{j-1}x^{\sigma^h},\qquad F_j(x)=\Nm_{E/K}(L_j(x)),\qquad j=1,2,3.
\]
These are homogeneous norm forms of degree seven in any $K$-basis of $W$. The telescoping identity $L_j(x)=\alpha^{\sigma^j}-\alpha$ gives $F_j(x)=D_j(\alpha)$. All three values are nonzero if $x\ne0$, since $7$ is prime. Set $\lambda=F_2/F_1$ and $\nu=F_3/F_1$ on $\PP(W)(K)=\PP^5(K)$. These ratios are invariant under the original projective action on $\alpha$: a common projective transformation multiplies the three cyclic products of differences by the same factor. They are also unchanged by cyclic shift. Equivalently they are the ratios $\Pi_2/\Pi_1,\Pi_3/\Pi_1$ on the normalized configuration space.
\begin{proposition}\label{prop:H7base}
For $\lambda\in K^*$ let $M_{1,\lambda}$ and $M_{2,\lambda}$ count points of $\PP(W)(K)$ satisfying, respectively,
\[
 F_2=\lambda F_1,\quad F_3=-F_1;
 \qquad F_2=\lambda F_1,\quad F_3=F_2.
\]
If $N_{i,\lambda}$ denotes the complete twisted configuration count in $V_i$ at this ratio (including all exceptional configurations), then
\begin{equation}\label{eq:H7base}
 N_{i,\lambda}=\frac{M_{i,\lambda}}{r+1},\qquad
 \mathcal H_{r,7,\sigma}=\frac{2}{r+1}\sum_{\lambda\in K^*}(M_{1,\lambda}+M_{2,\lambda}).
\end{equation}
\end{proposition}
\begin{proof}
Each projective point represents $r-1$ nonzero vectors, and each vector has $r$ preimages under $\sigma-1$. The free projective action on degree-seven elements has orbit size $r(r^2-1)$ by~\eqref{eq:quotient}. Since the ratios are invariant, division by that size gives the first equality. The second follows from the two incidence conditions, each counted twice.
\end{proof}
There is a corresponding ordinary multiplicative-character expression. Write $\widehat{K^*}$ for the group of multiplicative characters and $J_{\psi,\omega}=\sum_{[x]\in\PP(W)(K)}\psi(F_2/F_1)\omega(F_3/F_1)$. Orthogonality gives
\begin{equation}\label{eq:H7char}
 \mathcal H_{r,7,\sigma}=\frac{2}{r^2-1}\left(\sum_{\omega\in\widehat{K^*}}\omega(-1)J_{1,\omega}+\sum_{\omega\in\widehat{K^*}}J_{\omega^{-1},\omega}\right).
\end{equation}
Indeed, the first sum enforces $\nu=-1$, and the second enforces $\nu=\lambda$. This is a five-dimensional base-field character sum, not a two-dimensional formula.

For direct computation, normalize the first nonzero coordinate of $[x]$ to one and leave the last coordinate free on each chart, except for the last chart consisting of one point. On a resulting line $x=a+Tb$ put
\[
 P_j(T)=\prod_{h=0}^6\left(L_j(a)^{\sigma^h}+T L_j(b)^{\sigma^h}\right)\in K[T].
\]
These polynomials have degree at most seven. The number of roots of a nonzero $P$ in $K$ equals $\deg\gcd(P,T^r-T)$, with the count $r$ when $P=0$. Apply this to $P_1+P_3$ and $P_2-P_3$; imposing the extra equation $P_2-\lambda P_1=0$ gives the fiber counts. There are $r^4+r^3+r^2+r+1$ such coordinate lines and one point. Given a field basis, the total count requires $O(r^4\log r)$ base-field operations using modular exponentiation for each bounded-degree gcd; a direct loop over every $\lambda$ adds a factor $O(r)$ for the separate fiber counts. This avoids enumeration of the full extension field.

\begin{proposition}[Fiberwise congruences]\label{prop:H7cong}
For every odd prime power $r$ and each generator $\sigma$ of the degree-seven extension,
\begin{align}
 N_{1,\lambda}&\equiv\ind_{\{p=29,\ \lambda=17\}}\pmod7,\label{eq:H7cong1}\\
 N_{2,\lambda}&\equiv\ind_{\{p=43,\ \lambda=36\}}\pmod7.\label{eq:H7cong2}
\end{align}
In particular $\mathcal H_{r,7,\sigma}\equiv2\ind_{\{p=29\}}+2\ind_{\{p=43\}}\pmod{14}$.
\end{proposition}
\begin{proof}
The cyclic shift $\rho$ preserves each ratio fiber and its twisted condition; its orbits have size one or seven. A fixed configuration has all normalized coordinates in $K$ by $P^\sigma=\rho(P)=P$. It is an ordinary projective orbit by the proof of Lemma~\ref{lem:primedesc}. For $p=7$, the translation orbit has $\lambda=2,\nu=3$, satisfying neither condition. Otherwise normalize the orbit over an algebraic closure to $(1,\zeta,\ldots,\zeta^6)$ for $\zeta$ of order seven. The ratios are $\lambda=(1+\zeta)^7,\nu=(1+\zeta+\zeta^2)^7$. Put $t=\zeta+\zeta^{-1}$. Then
\[
 f(t)=t^3+t^2-2t-1=0,\quad
 \lambda=-14t^2-28t-5,\quad \nu=56t^2+126t+45,
\]
by reduction of the two powers modulo $f$. The condition $\nu=-1$ is $g_1=28t^2+63t+23=0$ and $\nu=\lambda$ is $g_2=35t^2+77t+25=0$. The identities
\[
 112f-(4t-5)g_1=3-t,\qquad175f-(5t-6)g_2=-13t-25
\]
show that the first requires $t=3$ and $p=29$, since $f(3)=29$ and $g_1(3)=16\cdot29$. The second excludes $p=13$ and otherwise requires $t=-25/13$; the evaluations $13^3f(-25/13)=-29\cdot43$ and $13^2g_2(-25/13)=25\cdot43$ force $p=43$. Conversely, $\zeta=7$ in characteristic 29 gives $(\lambda,\nu)=(17,-1)$, and $\zeta=16$ in characteristic 43 gives $(36,36)$; both have order seven. Their inverses yield the same normalized projective orbit via inversion. In either characteristic $\alpha^\sigma=\zeta\alpha$ has a nonzero solution by the norm-one criterion, and all such solutions differ by a factor in $K^*$. The parameter $t$ uniquely determines the inverse pair of eigenvalue ratios, so each case yields exactly one fixed configuration. Counting the other orbits in multiples of seven proves the congruences.
\end{proof}
\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrr}\toprule
$r$ & Coordinate lines & $N_1$ & $N_2$ & $\mathcal H$\\\midrule
3&121&49&42&182\\
5&781&147&168&630\\
7&2801&406&392&1596\\
11&16105&1435&1463&5796\\\bottomrule
\end{tabular}
\caption{Base-field norm counts for the three generator representatives modulo inversion in the indicated prime fields. The separate ratio-fiber outputs are included in the supplementary material.}\label{tab:norm7base}
\end{table}
The examples in Table~\ref{tab:norm7base} also have equal fiber counts for the three representatives. This is numerical evidence, not a proof of generator independence; the asymptotic of Theorem~\ref{thm:H7} still uses Lang--Weil.

\subsection{Uniform sparsity for fixed odd relative degree}
Let $\mathcal E_{\rm orb}$ be the set of parameters $u$ for which some large fiber with normalized parameter $u$ or $-u$ is not of type I, and $\mathcal E_{\rm V}$ the analogous set for type V. Both fiber types are preserved by simultaneous reflection $v\mapsto-v$, $z\mapsto-z$.
\begin{theorem}\label{thm:sparse}
For fixed odd $m\ge3$,
\[
 |\mathcal E_{\rm orb}|=O_m(r^{m-3}),\qquad
 |\mathcal E_{\rm V}|=O_m(r^{m-5})\quad(m\ge7).
\]
For $m=9$ the latter improves to $|\mathcal E_{\rm V}|\le2r^3+2$. Outside $\mathcal E_{\rm orb}$,
\begin{equation}\label{eq:genericbound}
 \delta_{F_u}\le 2+2U_1\le r/2+3(m-1)\sqrt r+5/2.
\end{equation}
\end{theorem}
\begin{proof}
Choose a $K$-basis $e_0,\ldots,e_{m-1}$ of $E$ and write $\alpha=\sum_j e_j t_j$. Over an algebraic closure set $X_i=\sum_j e_j^{\sigma^i}t_j$. This is an invertible linear change of variables: a linear relation among its rows would give a nontrivial linear combination of Frobenius powers vanishing on every $\alpha\in E$, contrary to the polynomial degree argument in Lemma~\ref{lem:descent}. In these coordinates $D_a=\prod_i(X_{i+a}-X_i)$. For $2\le j\le m-2$, $D_{j-1}+D_{j+1}$ is a nonzero polynomial of degree $m$: an equality up to sign would imply equality of the linear-factor multisets, requiring $j-1\equiv\pm(j+1)\pmod m$, impossible for odd $m$ in this range. Thus it has at most $mr^{m-1}$ zeros over $K$. Divide by the free projective orbit size $r^3-r$ and sum over $j$ to obtain $\mathcal H=O_m(r^{m-4})$ (with zero incidences if $m=3$).

For type V, the three disjoint edges in~\eqref{eq:collinear} give the polynomial in their six endpoints
\[
 F=(ab-cd)(e+f-c-d)-(a+b-c-d)(ef-cd).
\]
It is absolutely irreducible: as a polynomial in $f$ its coefficient and constant term are coprime. Writing $U=ab-cd,V=a+b-c-d$, substitution of $e=U/V$ in the constant term gives $(U-Vc)(U-Vd)/V$, with $U-Vc=(a-c)(b-c)$ and $U-Vd=(a-d)(b-d)$. Since $U,V$ are coprime, primitivity and irreducibility follow. The cyclic shift of this condition by one is a distinct irreducible polynomial, because the six-element index set cannot be invariant under a cyclic shift of odd length $m\ge7$. Each polynomial genuinely involves all six variables. The two polynomials are relatively prime. To bound their common zeros in the original $K$-coordinates, assume $r>6$ (smaller $r$ can be absorbed into the constant). Choose a $K$-direction at which the product of their leading homogeneous parts is nonzero; such a direction exists by the degree-six polynomial zero bound. Use it as the last coordinate direction. Both polynomials then have nonzero constant leading coefficients in that coordinate. Their resultant in the last variable is a nonzero polynomial of degree at most $18$ in the other coordinates. Any common zero projects to a zero of this resultant, and at most three last coordinates are possible over each projection. The elementary polynomial zero bound now gives at most $54r^{m-2}$ common zeros. Divide by $r^3-r$ and sum over finitely many index pairs to get $\mathcal C=O_m(r^{m-5})$. These bounds remain valid when proper subfield orbits are included, as all admissible indices still satisfy the polynomial constraints in the $m$-dimensional space. Now apply Theorem~\ref{thm:counts}; Theorem~\ref{thm:C9} gives the sharper degree-nine bound. Outside the exceptional set, both mixed branches have at most $U_1$ effective roots, including small fibers since $U_1\ge2$. This gives~\eqref{eq:genericbound}.
\end{proof}
The exceptional proportions are thus $O_m(r^{-3})$ for all nontrivial orbit coincidences, $O_m(r^{-5})$ for type V, and $O(r^{-6})$ for type V in degree nine. In particular, for fixed odd $m$ and sufficiently large $r$, almost all parameters satisfy $\delta_{F_u}<r+1$.

\section{Six-solution criteria for fixed-subfield parameters}\label{sec:six}
\subsection{Candidate formulas and the conic reduction}
For $v\in K\setminus\{\pm1\}$, the same-sign candidate at sign $e=\pm1$ is $Z_e=L^{-1}(2c/(v+e))$. It is counted if both $\eta((Z_e-1)/2),\eta((Z_e+1)/2)$ lie in $\{0,e\}$; the boundary convention is unambiguous. For the mixed branch at sign $e=\eta(t+1)$ define $R_e=v^2-1+2ec$. Its candidates are $z=-ev+w$ with $w^{s+1}=R_e$. If $R_e=0$ there is only $w=0$; a nonsquare $R_e$ has no preimages; a nonzero square has two, obtained by solving $w^2=R_e^\ell$ with $\ell((s+1)/2)\equiv1\pmod{(Q-1)/2}$. Retain a candidate exactly when the characters of $(z+1)/2,(z-1)/2$ are $e,-e$. This is an exact evaluation of $N_v(c)$ with at most six candidates.

The possible uniformities for subfield parameters are precisely $\{2,3,4,5,6\}$ when parameters and fields are allowed to vary: the upper and lower caps follow from Propositions~\ref{prop:subfield}, \ref{prop:notPN}, and the five values are witnessed in Table~\ref{tab:subexamples}. This does not yet give a classification for every individual parameter without a search over derivative values.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrrrll@{}}\toprule
$p$&$n$&$k$&$u$ & field modulus & $\delta$\\\midrule
5&3&1&2&$X^3+4X+2$&2\\
3&3&1&0&$X^3+X^2+2X+1$&3\\
3&5&1&0&$X^5+X^4+2X^3+X^2+X+1$&4\\
5&5&1&2&$X^5+4X^4+4X^3+4X^2+3$&5\\
7&5&1&2&$X^5+3X^4+6X^3+2X^2+5X+2$&6\\\bottomrule\end{tabular}
\caption{Examples for the five possible subfield uniformities, verified by normalized derivative enumeration.}\label{tab:subexamples}
\end{table}

On $K$, the restriction of $F_u$ is $G_u(x)=(\chi(x)+u)x^2$, since $x^\sigma=x$ and $\eta|_K=\chi$. Thus $\delta_{F_u}\ge\delta_{G_u}$, and six solutions over $K$ imply six over $E$.

\paragraph{The eight sign conditions.}
Suppose $r\equiv1\pmod4$, and $u\in K\setminus\{0,\pm1,\pm3\}$ with $\chi(u^2-1)=-1$. Choose $v=u$ or $-u$ so that $\chi(v+1)=1,\chi(v-1)=-1$; changing sign exchanges the two square classes. Throughout the remainder of this section put
\begin{equation}\label{eq:AB}
 \begin{gathered} A=v+1,\quad B=v-1,\quad L_0=2AB,\quad \tau=\chi(2),\\ c_0=L_0-A^2=A(v-3),\quad d_0=L_0-B^2=B(v+3).\end{gathered}
\end{equation}
The symbol $L_0$ is a scalar, distinct from the linearized map $L$. The four mixed candidates of the patched square are $z=-v\pm w$ and $z=v\pm y$, where
\begin{equation}\label{eq:conic}
 w^2=AB+2c,\quad y^2=AB-2c,\qquad w^2+y^2=L_0.
\end{equation}
Define the eight functions and their target characters on the conic $\mathcal Q$ as follows:
\begin{table}[htbp]\centering
\begin{tabular}{@{}cclccl@{}}\toprule
$i$&$f_i$&$\epsilon_i$&$i$&$f_i$&$\epsilon_i$\\\midrule
1&$w-A$&$-\tau$&5&$y+B$&$\tau$\\
2&$-w-A$&$-\tau$&6&$-y+B$&$\tau$\\
3&$w-B$&$\tau$&7&$y+A$&$-\tau$\\
4&$-w-B$&$\tau$&8&$-y+A$&$-\tau$\\\bottomrule\end{tabular}
\caption{Eight functions and signs for the four mixed solutions.}\label{tab:signs}
\end{table}
A point with $wy\ne0$ and $\chi(f_i)=\epsilon_i$ for all $i$ gives four distinct mixed solutions. It also gives two same-sign solutions. To verify this last statement, multiply the characters in each pair: $A^2-w^2=2(A-c)$, $B^2-w^2=-2(B+c)$, $B^2-y^2=2(c-B)$, and $A^2-y^2=2(c+A)$. Consequently $\chi(c\pm A)=\chi(c\pm B)=\tau$. The same-sign candidates $z=c/A,c/B$ therefore have both desired characters because $\chi(A)=1,\chi(B)=-1$. The four mixed and two same-sign roots are disjoint by their sign conditions. Conversely, for a six-root derivative of the patched square with $\chi(-1)=1$, the mixed character pair products force these same conditions on $c\pm A,c\pm B$, hence the same-sign candidates force $\chi(A)=1,\chi(B)=-1$. We use only the sufficient direction for $F_u$.

\subsection{Character projection and its initial estimate}
We now count sign-admissible conic points rather than individual derivative roots. The projection requires three checks: the affine indicator, the extension to the two points at infinity, and the removal of the possible points with $wy=0$. These checks yield an exact counting identity before any character-sum estimate is applied.

Each $f_i$ has two distinct simple zeros on the geometric conic and simple poles at its two points at infinity. The zeros are simple because the remaining coordinate squared is $A(v-3)$ or $B(v+3)$, nonzero in the current parameter layer. Distinct functions have disjoint zero sets: for the same coordinate, a common zero would give $A=\pm B$ or $AB=0$; for different coordinates it would give $2A^2=L_0$, $2B^2=L_0$ or $A^2+B^2=L_0$. All are excluded by the hypotheses and $A-B=2$.

We will count the prescribed signs directly, without forming the degree-$256$ covering curve. Choose $i\in K$ with $i^2=-1$ and use the conic parameter
\[
 T=w+iy,\qquad w=\frac{T^2+L_0}{2T},\qquad y=\frac{T^2-L_0}{2iT}.
\]
The affine conic is parametrized by $T\in K^*$. Write $f_j=\kappa_j Q_j(T)/T$, with $\kappa_j\in K^*$ and $Q_j$ a monic quadratic. The eight quadratics are square-free, have disjoint roots, and have no zero root, by the preceding zero-set argument. Let $q_j(X,Y)=Y^2Q_j(X/Y)$ be their homogeneous forms. For $I\subseteq[8]$ put
\[
 \epsilon_I=\prod_{j\in I}\epsilon_j,\qquad
 P_I(X,Y)=(XY)^{|I|\bmod2}\prod_{j\in I}\kappa_j q_j(X,Y).
\]
Here $P_\varnothing=1$. For any even-degree homogeneous form $P$, write
\[
 \mathsf S_r(P)=\sum_{[X:Y]\in\PP^1(K)}\chi(P(X,Y)).
\]
This is well-defined because the degree is even. At $T\in K^*$, $\chi(P_I(T,1))=\prod_{j\in I}\chi(f_j)$; the extra power of $T$ removes the denominator modulo squares. The degree of the square-free form $P_I$ for $I\ne\varnothing$ is $2|I|+2(|I|\bmod2)$. Put $g_I=|I|-1+(|I|\bmod2)$, so the degree is $2g_I+2$. The standard character-sum form of Hasse--Weil--Serre~\cite{Serre,Stichtenoth} gives $|\mathsf S_r(P_I)|\le g_Ih_r$: indeed the double cover with this binary form has genus $g_I$ and point count $r+1+\mathsf S_r(P_I)$. This is the only square-root estimate needed for the six-solution theorem.

Let $N$ count the affine conic points having all eight prescribed nonzero signs, including any with $wy=0$. At an affine point where all $f_j$ are nonzero, the factor $(1+\epsilon_j\chi(f_j))/2$ is exactly the indicator of the $j$th required sign. Thus the unnormalized product $\prod_j(1+\epsilon_j\chi(f_j))$ equals $256$ if all eight conditions hold, and zero if at least one fails. A zero of some $f_j$ needs a separate check, since its own factor is then $1$, not $0$. At a zero of $f_j$, the partner function involving the opposite sign of the same coordinate has the wrong character: for instance at $w=A$ the character of $-w-A=-2A$ is $\tau$, not $-\tau$; at $w=B$ the character of $-w-B=-2B$ is $-\tau$, not $\tau$. The other six cases follow by reflections or exchange of coordinates. Thus no zero needs to be subtracted from the product expansion. At either of the two endpoints $T=0,\infty$, the odd-cardinality terms vanish because $P_I$ has a factor $XY$. In the even-cardinality terms the signs come from the leading coefficients $\ell_j$ of the simple poles of $f_j$ at that endpoint, in a common local parameter. The total, including $I=\varnothing$, is
\[
 \frac12\left(\prod_{j=1}^8(1+\epsilon_j\chi(\ell_j))
            +\prod_{j=1}^8(1-\epsilon_j\chi(\ell_j))\right)=0.
\]
Both products vanish because $f_1=w-A$ and $f_3=w-B$ have the same leading coefficient and opposite prescribed signs. Summing the product over $K^*$ counts $256N$. Adding the two endpoints changes this total by zero. On the other hand, expanding first and then summing over $\PP^1(K)$ gives $\sum_{I\subseteq[8]}\epsilon_I\mathsf S_r(P_I)$. The empty subset contributes exactly $r+1$. Moving the nonempty-subset terms to the negative-trace notation therefore gives the exact identity
\begin{equation}\label{eq:projection8}
 256N=r+1-\mathcal T_v,\qquad
 \mathcal T_v=\sum_{\emptyset\ne I\subseteq[8]}\epsilon_I a_r(C_I),\quad
 a_r(C_I)=-\mathsf S_r(P_I),
\end{equation}
where $C_I$ denotes the double cover with binary form $P_I$. The independent bound is
\begin{equation}\label{eq:budget}
 |\mathcal T_v|\le h_r\sum_{j=1}^8\binom{8}{j}\bigl(j-1+(j\bmod2)\bigr)=897h_r.
\end{equation}
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrr@{}}\toprule
Genus & Number of terms & Initial weighted genus \\\midrule
1&36&36\\
3&126&378\\
5&84&420\\
7&9&63\\\midrule
Total&255&897\\\bottomrule
\end{tabular}
\caption{The initial weight of the character-sum estimate.}\label{tab:genus}
\end{table}
The points with $wy=0$ are absent when $\tau=1$, since $\chi(L_0)=-\tau$; otherwise at most four affine points have $wy=0$. Hence six distinct solutions exist if
\begin{equation}\label{eq:criterion0}
 r+1-|\mathcal T_v|>1024\ind_{\{\tau=-1\}}.
\end{equation}
The remaining task is to bound $\mathcal T_v$ by less than $897h_r$. We do so entirely through exact identities between one-variable character sums.

\subsection{Symmetry and elementary character-sum cancellation}
The initial estimate counts all nonempty subsets separately. To improve it we group products with identical signed sums, descend eight chosen orbits to one-variable sums, and use four identities to cancel selected terms. The orbit sizes are retained throughout, so no reduction is attributed merely to grouping.

Write $a(f)=-\sum_{x\in K}\chi(f(x))-\ind_{\{\deg f\text{ even}\}}\chi(\operatorname{lc} f)$ for a square-free polynomial $f$. The last term is the correction at infinity, so $|a(f)|\le\lfloor(\deg f-1)/2\rfloor h_r$. We use the same negative projective sum for binary forms. Multiplying a form by a scalar multiplies its sum by the scalar's character, and an invertible projective substitution preserves the sum.

Put $q_0(X)=L_0-X^2$. Define
\begin{align*}
 \mathscr D_L(f)&=a(f)+a((L-X^2)f),\\
 \mathscr M_L(P)&=\sum_{i,j\in\{0,1\}}a(X^i(L-X)^jP).
\end{align*}
For a product $f(w)$ on the conic, its trace is $\mathscr D_{L_0}(f)$: count the $1+\chi(L_0-w^2)$ choices of $y$ and multiply by $\chi(f(w))$. At either point at infinity odd pole order gives zero, whereas for even degree the two contributions are $\chi(\operatorname{lc} f)$, in agreement with the two sums since $\chi(-1)=1$. For a product depending on $X=w^2$, the analogous count is $(1+\chi(X))(1+\chi(L_0-X))$, giving $\mathscr M_{L_0}$. For the cubic $P$ below, the two even-degree terms supply the two infinity corrections. Likewise $t=w\pm y$ has complementary square $2L_0-t^2$, giving $\mathscr D_{2L_0}$. Finally, substitution of $T=z^2$ in a cubic $Q$ gives $a(Q(z^2))=a(Q)+a(TQ)$, with the same infinity convention. All these applications have square-free polynomials with distinct factors under the hypotheses of~\eqref{eq:AB}.

Since $\chi(-1)=1$, replace the eight functions by $A\pm w,B\pm w,A\pm y,B\pm y$, assigning weights $-\tau$ to $A$ and $\tau$ to $B$. The reflections of $w,y$ and exchange of the coordinates generate a group of eight elements preserving both the conic and the signed character products. For an orbit $\mathcal O$, choose a representative $I_{\mathcal O}$ and write $n_{\mathcal O}=|\mathcal O|$. The sign $\epsilon_I$ and projective sum are constant on $\mathcal O$ because coordinate reflections and exchange permute conic points and preserve the weights. Consequently
\[
 \mathcal T_v=\sum_{\mathcal O\ne\{\varnothing\}}n_{\mathcal O}\epsilon_{I_{\mathcal O}}a_r(C_{I_{\mathcal O}}).
\]
Here the original bound from each orbit is $n_{\mathcal O}g_{I_{\mathcal O}}h_r$. Burnside's lemma gives the generating polynomial for the numbers of orbits by cardinality:
\begin{align*}
 \frac18\bigl((1+z)^8+2(1+z)^4(1+z^2)^2+3(1+z^2)^4+2(1+z^4)^2\bigr)
 ={}&1+2z+7z^2+10z^3+15z^4\\
 &+10z^5+7z^6+2z^7+z^8.
\end{align*}
There are $54$ nonempty orbits. This grouping alone does not lower the weighted genus because orbit multiplicities must be retained.

We select the eight distinct orbits in Table~\ref{tab:orbitbudget}. Set
\begin{align*}
 E_0&=(X+A)(X^2-B^2), & P&=(X-A^2)(X-B^2)(X-d_0),\\
 G&=(X-A)(X^2-B^2)(X^2-d_0), & E_A&=(X-A)(X^2-d_0),\\
 E_B&=(X-B)(X^2-c_0), & R&=\tfrac14((X-A)^2-c_0)((X-B)^2-d_0),\\
 F&=(X-B)(X^2-d_0), & J&=(X-A)F.
\end{align*}
In the table a pair $A\pm w$, for example, means both factors, not a choice of one. The identities follow by reflection and exchange, and by replacing $y^2$ with $L_0-w^2$ or $w^2$ with $L_0-y^2$. The row involving $R$ uses $t=w-y$, for which $(w-A)(y+A)=-((t-A)^2-c_0)/2$ and similarly for $B$.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}llll@{}}\toprule
Representative product & Size & Weight & Trace after descent\\\midrule
$(A+w)(B^2-w^2)$ &4&$-\tau$&$\mathscr D_{L_0}(E_0)$\\
$(A^2-w^2)(B^2-w^2)(B^2-y^2)$ &2&1&$\mathscr M_{L_0}(P)$\\
$(A-w)(B^2-w^2)(B^2-y^2)$ &4&$-\tau$&$\mathscr D_{L_0}(G)$\\
$(B-w)(A^2-y^2)$ &4&$\tau$&$\mathscr D_{L_0}(E_B)$\\
$(A-w)(B^2-y^2)$ &4&$-\tau$&$\mathscr D_{L_0}(E_A)$\\
$(A-w)(B-w)(A+y)(B+y)$ &4&1&$\mathscr D_{2L_0}(R)$\\
$(B^2-w^2)(B-y)$ &4&$\tau$&$\mathscr D_{L_0}(F)$\\
$(B^2-w^2)(B-y)(A-y)$ &4&$-1$&$\mathscr D_{L_0}(J)$\\\bottomrule
\end{tabular}
\caption{Eight disjoint full symmetry orbits. Each row represents the indicated number of original subsets, with a common weight and trace.}\label{tab:orbitbudget}
\end{table}
To check disjointness directly, record for each coordinate the number of selected $A$ and $B$ factors, and, when both counts are one, whether their signs agree. A coordinate reflection changes both signs together; exchange interchanges the two coordinate records. These data distinguish the eight rows. Their sizes sum to $30$ original nonempty subsets. The original weight is therefore $4\cdot3+2\cdot5+4\cdot5+4\cdot3+4\cdot3+4\cdot3+4\cdot3+4\cdot3=102$, using $g_I=|I|-1+(|I|\bmod2)$. We now derive four identities which account for all the required cancellations.

\paragraph{Four elementary identities.}
First, using $A-B=2$,
\[
 P(AB-2X)=-8E_0(X),\qquad a(P)=\tau a(E_0).
\]
Second, homogenize $G$ to $G_h(X,Z)=Z(X-AZ)(X^2-B^2Z^2)(X^2-d_0Z^2)$. Under $(X',Z')=(-BX+d_0Z,-X+BZ)$ the four factors become
\begin{align*}
 Z'&=-(X-BZ), & X'-AZ'&=2(X+BZ),\\
 X'^2-B^2Z'^2&=-8B^2Z(X-AZ), & X'^2-d_0Z'^2&=-4B(X^2-d_0Z^2).
\end{align*}
Consequently $G_h(X',Z')=-64B^3G_h(X,Z)$. The transformation is invertible since $B^2-d_0=-4B\ne0$, and $\chi(-64B^3)=-1$. Permutation of projective points gives $a(G)=0$.

Third, homogenize $(2L_0-X^2)R$ to $P_h(X,Z)$. The substitution $(X,Z)=(2A+2Bz,1+z)$ gives $P_h(2A+2Bz,1+z)=Q(z^2)$, where
\[
 Q(T)=32((v-3)T-A)(BT-(v+3))(BT-A).
\]
Indeed, the three quadratic factors before multiplication by $1/4$ become $8(Bz^2-A)$, $-4((v-3)z^2-A)$, and $-4(Bz^2-(v+3))$. The substitution has determinant of absolute value $4$ and thus is invertible in odd characteristic. To identify $a(Q)$ and $a(TQ)$, we recall the elementary cubic sum identity: for $b\ne0$ the substitution $t=X+b/X$ on $K^*$ has $1+\chi(t^2-4b)$ preimages and $X(X^2+aX+b)=X^2(t+a)$. Summing and then translating $U=t+a$ gives
\begin{equation}\label{eq:cubicidentity861}
 a\bigl(X(X^2+aX+b)\bigr)=a\bigl(U(U^2-2aU+a^2-4b)\bigr).
\end{equation}
Here $\sum_t\chi(t+a)=0$; both cubic sums have zero infinity correction. This is the familiar trace equality associated with an elliptic $2$-isogeny~\cite{Silverman}, proved here by finite-field substitution. Translate $E_A,E_B$ by $A,B$ respectively and use $A^2-d_0=B^2-c_0=4$. Their trace-equivalent cubics are $X(X-2B)(X-2(v+3))$ and $X(X-2A)(X-2(v-3))$. Writing $\widetilde Q(T)=T^3Q(1/T)$, direct substitutions give
\begin{align*}
 Q\left(\frac AB+\frac{X}{(v-3)B}\right)
 &=\frac{32}{(v-3)^2B}X(X-2A)(X-2(v-3)),\\
 \widetilde Q\left(\frac BA-\frac{X}{A(v+3)}\right)
 &=\frac{32}{A(v+3)^2}X(X-2B)(X-2(v+3)).
\end{align*}
The inversion preserves the trace of $TQ$, and the constants have characters $-\tau,\tau$. The square-variable identity now gives
\[
 a((2L_0-X^2)R)=a(Q)+a(TQ)=\tau(a(E_A)-a(E_B)).
\]

Fourth, use $A^2-d_0=4$ and $B^2-d_0=-4B$ to obtain
\begin{align*}
 T^4J(A+1/T)&=(2T+1)(4T^2+2AT+1)=:\widetilde J(T),\\
 \widetilde J(X/4-1/2)&=\tfrac18X(X^2+2BX-4B)=\tfrac18 F(B+X).
\end{align*}
The first identity is an invertible projective substitution on the quartic binary form, including the point at infinity. Thus $a(J)=\tau a(F)$. This adds a cancellation between the last two rows of Table~\ref{tab:orbitbudget} without using any new isogeny relation.

\subsection{The reduced budget and the six-solution theorem}
Let $\mathcal U_v$ be the total signed trace over the eight full orbits in Table~\ref{tab:orbitbudget}. The table gives
\begin{align*}
 \mathcal U_v={}&2\mathscr M_{L_0}(P)-4\tau\mathscr D_{L_0}(E_0)-4\tau\mathscr D_{L_0}(G)\\
 &+4\tau(\mathscr D_{L_0}(E_B)-\mathscr D_{L_0}(E_A))+4\mathscr D_{2L_0}(R)\\
 &+4\tau\mathscr D_{L_0}(F)-4\mathscr D_{L_0}(J).
\end{align*}
Expand the descent operators before estimating their summands. The identity $a(P)=\tau a(E_0)$ reduces the coefficient of $a(E_0)$ from $-4\tau$ to $-2\tau$. The term $a(G)$ vanishes. The complementary term in $\mathscr D_{2L_0}(R)$ cancels the two terms $4\tau(a(E_B)-a(E_A))$. Finally $a(J)=\tau a(F)$ cancels the two remaining low-degree terms $4\tau a(F)-4a(J)$. Thus all the selected cancellations are summarized by one equality:
\begin{equation}\label{eq:group861}
\begin{aligned}
 \mathcal U_v={}&-2\tau a(E_0)-4\tau a(q_0E_0)\\
 &+2\bigl(a(XP)+a((L_0-X)P)+a(X(L_0-X)P)\bigr)\\
 &-4\tau a(q_0G)+4\tau\bigl(a(q_0E_B)-a(q_0E_A)\bigr)\\
 &+4a(R)+4\tau a(q_0F)-4a(q_0J).
\end{aligned}
\end{equation}
For each term the bound follows from its degree and square-freeness, with the original nondegeneracy conditions. In particular the roots of $P$ are distinct and avoid $0,L_0$; the cubics and quartics in the table have distinct roots, and the complementary factors do not meet their roots. These facts also follow from the disjoint simple zeros of the original eight functions on the conic. Table~\ref{tab:budget} displays the entire accounting.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrr@{}}\toprule
Term or block in~\eqref{eq:group861} & Weighted genus & Total \\\midrule
$a(E_0),a(q_0E_0)$ & $2+8$&10\\
$a(XP),a((L_0-X)P),a(X(L_0-X)P)$ & $2+2+4$&8\\
$a(q_0G)$ & $4\cdot3$&12\\
$a(q_0E_B),a(q_0E_A)$ & $4\cdot2+4\cdot2$&16\\
$a(R)$ & $4\cdot1$&4\\
$a(q_0F),a(q_0J)$ & $4\cdot2+4\cdot2$&16\\\midrule
Selected orbits after cancellation &&66\\
Unselected orbits (unchanged) &&795\\\midrule
Total &&861\\\bottomrule
\end{tabular}
\caption{Weighted genus in the eight-orbit identity. The original eight orbits have weighted genus $102$, so their complement has weight $897-102=795$.}\label{tab:budget}
\end{table}
\begin{theorem}\label{thm:861}
For every odd prime power $r\equiv1\pmod4$ and every $u\in K\setminus\{0,\pm1,\pm3\}$ with $\chi(u^2-1)=-1$, the weighted trace in~\eqref{eq:projection8} satisfies
\begin{equation}\label{eq:861}
 |\mathcal T_v|\le861h_r.
\end{equation}
For any odd relative degree $m$ and admissible exponent $k$,
\begin{equation}\label{eq:sixcriterion}
 r+1-861\lfloor2\sqrt r\rfloor>1024\ind_{\{\chi(2)=-1\}}
 \quad\Longrightarrow\quad\delta_{F_u}=6.
\end{equation}
\end{theorem}
\begin{proof}
The original signed sum has weighted genus $897$. By Table~\ref{tab:orbitbudget}, the eight disjoint orbits have weight $102$; equation~\eqref{eq:group861} and Table~\ref{tab:budget} replace that weight by $66$. Apply Hasse--Weil--Serre to this sum and the remaining $46$ orbits to obtain $(66+795)h_r$. Under the strict inequality in~\eqref{eq:sixcriterion}, equation~\eqref{eq:projection8} then gives $N>4\ind_{\{\chi(2)=-1\}}$. At least one point has $wy\ne0$ by the boundary check in~\eqref{eq:criterion0}; the preceding conic argument gives six distinct derivative roots. Proposition~\ref{prop:subfield} supplies the matching upper bound. This proof is independent of the open joint-fiber and generator-independence questions in Section~\ref{sec:config}.
\end{proof}
The continuous sufficient thresholds obtained using $h_r\le2\sqrt r$ are
\[
 r\ge\begin{cases}2\,965\,284,&r\equiv1\pmod8,\\2\,967\,330,&r\equiv5\pmod8.\end{cases}
\]
Indeed, $1722^2=2\,965\,284$, and $r-1722\sqrt r>1023$ at $r=1722^2+2046$ and thereafter. Using the integer trace bound gives the slightly sharper thresholds
\begin{equation}\label{eq:thresholds}
 r\ge\begin{cases}2\,964\,425,&r\equiv1\pmod8,\\2\,967\,173,&r\equiv5\pmod8.\end{cases}
\end{equation}
For verification, write $h=\lfloor2\sqrt r\rfloor$. Failure of the strict inequality in~\eqref{eq:sixcriterion} implies $r\le861h-1+1024\ind_{\{\chi(2)=-1\}}$ and $r\ge h^2/4$. Thus for $\chi(2)=1$ one has $h\le3443$; the largest possible failing integer in residue class $1$ modulo $8$ is $2\,964\,417$. For $\chi(2)=-1$ one has $h\le3445$; the largest possible failing integer in residue class $5$ is $2\,967\,165$. These are sufficient thresholds, not a classification of small fields.

\subsection{Additional fixed-subfield results}
\paragraph{A special characteristic-seventeen layer.}
The general budget~\eqref{eq:861} does not exhaust the additional cancellations that can occur at particular parameters. As an example take $r=17^d$ with $d$ odd, $u=7$, and choose $v=7$. Then $A=8,B=6,L_0=11$ in $\F_{17}$ and a square root of $-1$ is $i=4$. The parameter $T=w+iy$ on the conic gives $w=(T^2+L_0)/(2T)$ and $y=(T^2-L_0)/(2iT)$. The eight numerator quadratics are
\begin{align*}
 Q_1&=T^2+T+11,& Q_2&=T^2-T+11,\\
 Q_3&=T^2+5T+11,& Q_4&=T^2-5T+11,\\
 Q_5&=T^2-3T+6,& Q_6&=T^2+3T+6,\\
 Q_7&=T^2-4T+6,& Q_8&=T^2+4T+6.
\end{align*}
All scalar factors omitted from the functions are squares in $\F_{17}$; the powers of $T$ are retained in the square-free homogeneous forms $P_I=(XY)^{|I|\bmod2}\prod_{j\in I}Y^2 Q_j(X/Y)$. All sixteen finite roots are distinct and nonzero, and the entire branch locus is $\PP^1(\F_{17})$. The companion certificate \texttt{cancel\_17\_7.csv} supplies 46 disjoint pairs of subsets $I,J$, each with a matrix $M\in\PGL_2(\F_{17})$ and an implicit scalar $\lambda$ such that
\[
 P_I(M(X,Y))=\lambda P_J(X,Y),\qquad \epsilon_I\epsilon_J\chi(\lambda)=-1.
\]
The companion verifier compares every coefficient, checks disjointness, and verifies the sign. The numbers of pairs in genera $1,3,5,7$ are $12,22,8,4$, removing weighted genus $24+132+80+56=292$. The budget is thus $605$ in this layer, and $r+1>605h_r$ implies six solutions. All identities persist under odd constant-field extensions. This special budget is a separate certificate: it is not combined additively with~\eqref{eq:861}, because some of the selected factors might overlap.

\paragraph{Other parameter layers.}
The necessity of $\chi(u^2-1)=-1$ for six solutions of $G_u$ in the $r\equiv1\pmod4$ layer was established in the conic argument. It does not provide such a necessity for $F_u$ over the full extension. In particular the six-root example in Table~\ref{tab:witness} shows that subfield arguments alone cannot classify the $r\equiv3\pmod4$ case.

A simple refinement holds for $u=0$ and $r\equiv1\pmod4$. The same-sign candidates are negatives of each other, and reflection preserves a same-sign pattern when $\chi(-1)=1$, so at most one is effective. Each mixed pair $\{z,-z\}$ contributes at most one root. Thus $\delta_{F_0}\le3$. When $r\equiv5\pmod8$, $c=0$ in the subfield gives three roots: $z=0$ and the two square roots of $-1$, whose product character at $z\pm1$ is $\chi(-2)=-1$. For $p>3$ and $r>169$ one can also find three roots by requiring
\[
 \chi(c-1/2)=\chi(c+1/2)=\tau,\qquad
 \chi(c-1)=\chi(c+1)=-\tau.
\]
These conditions ensure two mixed roots and one same-sign root of $G_0$. Expand the four linear-character conditions as in~\eqref{eq:projection8}, using the homogeneous binary form for each product (with a factor for infinity for odd cardinality). The four distinct linear roots ensure square-freeness. The contributions from subsets of sizes $1,2,3,4$ have genera $0,0,1,1$, respectively, so their total weight is $\binom43+\binom44=5$. Each of the four zero points, and infinity, contributes at most eight to the expanded sum; at a finite zero one factor is $1$ instead of $2$, and at infinity only the eight even-cardinality terms remain. The projective sum therefore guarantees a suitable $c$ when $r+1-5h_r>40$, in particular when $r>169$. This proves $\delta_{F_0}=3$ in the stated cases. The overlap of the four linear roots in characteristic three precludes this last argument there.

\section{Conclusion and open questions}
The proposed value $p^d+1$ is not a universal differential uniformity for character-patched Gold monomials. The projective algebraic root count must be combined with both the quadratic-character filter and the contribution of every derivative branch. We use established unfiltered root-count criteria to isolate the effect of character filtering, and obtain the differential-uniformity conclusions from the resulting norm and orbit calculations. For relative degree three the leading coefficient $1/4$ is determined uniformly and exact infinite families follow from vanishing traces. In relative degree nine the exceptional projective configurations are counted exactly and their effective signs are rigid, providing bounds differentiated by $r\bmod4$. Degree seven also admits an exact norm-form count over the fixed field, with congruences modulo seven for every ratio fiber. The fixed-subfield six-solution problem admits a direct character-sum method: a conic parametrization and exact sum identities give the uniform bound $861h_r$ in its nondegenerate layer.

Several questions remain. In degree nine with $r\equiv3\pmod4$, one can ask whether an effective type V fiber can coexist with an effective fiber of type II--IV. The reduction~\eqref{eq:jointnorm} and the directed exclusions above restrict this to explicit low-dimensional equations. A proof would give an upper bound with leading coefficient $5/4$ rather than $3/2$. For general odd prime relative degrees it is natural to ask whether type V is always absent; our exclusion for $3,5,7,11$ does not settle that question. A closed degree-seven norm count, its possible generator independence, and further uniform cancellations in the conic character sums are also open. Finally, a full exact classification of $\DU(p,n,k)$ and of all subfield parameters of uniformity $2,3,4,5,6$ would require additional arguments. None of these open assertions is used in the proved bounds of this paper.

\appendix
\section{Low-degree integer certificates for degree eleven}\label{app:eleven}
\textbf{Scope of the computer-assisted proof.} This appendix specifies a finite exact computation certifying the degree-eleven part of Theorem~\ref{thm:noV}. The initial elimination steps are computer-generated from determinant equations and small multivariate resultants. The subsequent pseudo-division and content tracking are hand-verifiable integer operations, with the polynomial multipliers checked over $\mathbb Z[H]$. The proof does not require the optional stronger geometric certificates or exploratory finite-field searches. Only nondegeneracy factors are discarded. Lemma~\ref{lem:primedesc} converts a nonzero certificate of degree less than eleven into a contradiction. This is a computer-assisted proof valid in every odd characteristic; it does not require the stronger exclusion of arbitrary geometric configurations.

Normalize the eleven distinct points to $(\infty,0,1,A,B,C,D,E,F,G,H)$, with homogeneous representatives $(1,0),(0,1),(1,1),(A,1),\ldots,(H,1)$. For adjacent representatives $(a,b),(c,d)$ set $P_j=(ac,ad+bc,bd)$. For $l=5$ or $6$ define the eleven determinant polynomials
\[
 f_j=\det(P_j,P_{j+2},P_{j+l}),\qquad j\pmod{11}.
\]
All variables are nonzero and different from one and from each other. For a list $W$ of remaining variables let
\[
 \mathcal L(W)=\{x,x-1:x\in W\}\cup\{x-y:x,y\in W,\ x\ne y\}.
\]
The complete list of factors discarded at each step is specified in Table~\ref{tab:certfactors}; factors differing by a sign are equivalent. All these factors are nonzero at an admissible configuration. Multiplicities of retained factors may be reduced to one, since over any field a product vanishes exactly when some factor vanishes. Integer content is always retained unless it is a unit. In particular a common prime divisor of coefficients is not an admissible factor to discard. The supplied scripts generate all determinants, take numerator polynomials after the justified rational substitutions, and retain the content of resultants. The identity giving a resultant as a polynomial combination of its input polynomials ensures the implication from any common root after reduction modulo $p$ to vanishing of the integer resultant modulo $p$, even if a leading coefficient becomes zero.
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.16\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}p{.45\linewidth}@{}}\toprule
Pattern & Operation & Allowed nonzero factors\\\midrule
$(2,3,6)$ & Initial substitutions & $H,C,B,C-H$; coefficient of $E$ certified below\\
 & Reduced determinant list & $\mathcal L(\{C,D,H\})$, $CD-H$\\
 & Substitute $D=-b/a$ & $a$ certified below; remove $H,H-1,C,C-H$\\
 & Resultants in $C$ & $H,H-1$\\\midrule
$(2,4,5)$ & Initial substitutions & $H,E,C-H$\\
 & Reduced determinant list & $\mathcal L(\{C,E,H\})$\\
 & Resultants in $E$ & $C,H,C-1,H-1,C-H$\\
 & Resultants in $C$ & $H,H-1$\\
\bottomrule
\end{tabular}
\caption{Nonzero denominators and removable factors in the degree-eleven certificate. The extra factor $CD-H$ equals $A-H$ in the first pattern. No numerical content other than a unit is removed.}\label{tab:certfactors}
\end{table}

\subsection*{Pattern $(2,3,6)$ ($l=5$)}
The four determinants $f_0,f_6,f_9,f_{10}$ are, respectively, $CD-A$, $FG-DE$, $GH-AB$, and $BC-BH-CH+H$. Setting them equal to zero yields
\[
 A=CD,\quad B=\frac{H(C-1)}{C-H},\quad G=\frac{CDB}{H},\quad F=\frac{EH}{CB}.
\]
After substitution $f_8=0$ is linear in $E$. Its numerator coefficients have resultant in $D$ equal to $C^2H(C-1)(C-H)^2(H-1)^2$ up to an irrelevant sign, so the coefficient of $E$ cannot vanish at a solution. Solve for $E$ and remove the nonzero factors, including $CD-H=A-H$. In the resulting list (ordered by the original indices, omitting zeros), the third equation is $a(C,H)D+b(C,H)=0$, where
\begin{align*}
 a&=(C-1)(C^3-C^2H-2C^2+CH^2+2CH-H^2),\\
 b&=-(C-H)(C^3-C^2H-2C^2+3CH-H).
\end{align*}
The resultant $\Res_C(a,b)=H^5(H-1)^7$ is nonzero at any admissible solution. Substitute $D=-b/a$ in the list, take numerators, omit zero polynomials, and remove the factors $H,H-1,C,C-H$. Call the resulting list $z_0,\ldots,z_4$. Take $\Res_C(z_0,z_i)$ for $i=1,\ldots,4$, deleting only the powers of $H,H-1$. Call the resulting integral polynomials $R_i(H)$. The degrees are $17,12,14,17$ in the implemented order (indices starting at one). Only $R_2,R_3$ are needed. Write them as $P_{12},Q_{14}$, respectively:
\begin{align*}
 P_{12}(H)={}&H^{12}+H^{11}+48H^{10}-692H^9+4002H^8-13448H^7\\
 &+29618H^6-43662H^5+42664H^4-26209H^3+9579H^2-1886H+153,\\
 Q_{14}(H)={}&H^{14}+4H^{13}-38H^{12}-66H^{11}+603H^{10}-414H^9\\
 &-3125H^8+9129H^7-13244H^6+10864H^5-5033H^4\\
 &+2753H^3-1934H^2+538H-63.
\end{align*}
Define the two integral remainders
\begin{align*}
 R&=Q_{14}-(H^2+3H-89)P_{12},\\
 S&=571^2 P_{12}-(571H-2378)R.
\end{align*}
Their leading terms are $R=571H^{11}+2949H^{10}+\cdots$ and $S=57242450H^{10}-577349861H^9+\cdots$. Since the last two integers are coprime, the reduction of $S$ in any characteristic is a nonzero polynomial of degree at most ten. The original configuration gives $S(H)=0$, contrary to Lemma~\ref{lem:primedesc}. The companion program also obtains a degree-one certificate of content one by integral pseudo-division; the two remainders above suffice for the proof.

\subsection*{Pattern $(2,4,5)$ ($l=6$)}
The four determinants $f_0,f_5,f_9,f_{10}$ are, respectively, $DE-A$, $EF-CD$, $GH-BC$, and $CD-CH-DH+H$. Setting them equal to zero yields
\[
 A=DE,\quad D=\frac{H(C-1)}{C-H},\quad F=\frac{CD}{E},\quad G=\frac{BC}{H}.
\]
Then the numerator of $f_4$ is linear in $B$, with coefficient $-(C-H)^2$ in the determinant orientation above, giving $B=H(C^2-2CH+EH-E+H)/(C-H)^2$. All denominators are nonzero. The same numerator and factor operations give six polynomials $F_0,\ldots,F_5$ in $(C,E,H)$, in their original determinant order. Use $F_4$ as the base and compute $\Res_E(F_4,F_i)$ for $i\ne4$. Delete only the indicated nonzero factors and retain the integer content and distinct remaining factors. Sort this list by total degree, preserving order in ties, and denote the resulting list by $z_0,\ldots,z_4$. Take $P_{74}=\Res_C(z_0,z_2)$ and $Q_{75}=\Res_C(z_0,z_3)$ after removing only powers of $H,H-1$. These have degrees $74,75$ and vanish at an admissible $H$.

The final step does not require factoring these two univariate polynomials. For an integral pair $P,Q$ use a pseudo-Euclidean sequence with explicitly tracked multipliers. Start with $R_0=P,R_1=Q$, writing $R_i=U_iP+V_iQ$. The initial multipliers are $(1,0),(0,1)$, and the pair may be interchanged to order degrees. At each step put $l_i=\operatorname{lc}(R_i)$, $e_i=\deg R_{i-1}-\deg R_i+1$ and compute the pseudo-division
\[
 l_i^{e_i}R_{i-1}=A_iR_i+\widetilde R_{i+1}.
\]
Update the multipliers by $\widetilde U_{i+1}=l_i^{e_i}U_{i-1}-A_iU_i$ and similarly for $V$. Divide all three polynomials by the gcd of their three integer contents (the content is the gcd of coefficients), never dividing only the remainder. Thus $R_i=U_iP+V_iQ$ remains an identity over $\mathbb Z[H]$ even after any reduction modulo a prime. Stop when the degree is at most four. For the pair $P_{74},Q_{75}$, the exact computation yields
\begin{equation}\label{eq:certB}
 S_4=U P_{74}+V Q_{75},\qquad \deg S_4=4,\qquad \operatorname{cont}(S_4)=2^{28},
 \quad U,V\in\mathbb Z[H].
\end{equation}
The program constructs and checks the polynomial identity over the integers, not just the content of a rational Euclidean remainder. The output is nonzero in every odd characteristic. Since $S_4(H)=0$, Lemma~\ref{lem:primedesc} again gives a contradiction. This completes the proof of Theorem~\ref{thm:noV} in degree eleven without an exceptional-characteristic saturation. The older, stronger geometric certificates remain optional supplementary material.



\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{BS} D. Bartoli and P. St\u{a}nic\u{a}, Non-existence of infinite APN families from patched monomials in odd characteristic, \emph{Cryptogr. Commun.} \textbf{18} (2026), 2025--2055. \href{https://doi.org/10.1007/s12095-026-00880-4}{doi:10.1007/s12095-026-00880-4}.
\bibitem{Bluher} A. W. Bluher, On $x^{q+1}+ax+b$, \emph{Finite Fields Appl.} \textbf{10} (2004), 285--305. \href{https://doi.org/10.1016/j.ffa.2003.08.004}{doi:10.1016/j.ffa.2003.08.004}.
\bibitem{BP} L. Budaghyan and M. Pal, Arithmetization-oriented APN permutations, \emph{Des. Codes Cryptogr.} \textbf{93} (2025), 1067--1088. \href{https://doi.org/10.1007/s10623-024-01487-7}{doi:10.1007/s10623-024-01487-7}.
\bibitem{CC} L.-A. Chen and R. S. Coulter, Bounds on the differential uniformity of the Wan--Lidl polynomials, \emph{Cryptogr. Commun.} \textbf{15} (2023), 1069--1085. \href{https://doi.org/10.1007/s12095-023-00634-6}{doi:10.1007/s12095-023-00634-6}.
\bibitem{JLSY} X. Jia, F. Li, H. Sun and Q. Yue, Irreducible factorizations of polynomials $x^{p^k+1}-bx+b$ over a finite field, \emph{Finite Fields Appl.} \textbf{110} (2026), 102740. \href{https://doi.org/10.1016/j.ffa.2025.102740}{doi:10.1016/j.ffa.2025.102740}.
\bibitem{KCM} K. H. Kim, J. Choe and S. Mesnager, Solving $X^{q+1}+X+a=0$ over finite fields, \emph{Finite Fields Appl.} \textbf{70} (2021), 101797. \href{https://doi.org/10.1016/j.ffa.2020.101797}{doi:10.1016/j.ffa.2020.101797}.
\bibitem{LW} S. Lang and A. Weil, Number of points of varieties in finite fields, \emph{Amer. J. Math.} \textbf{76} (1954), 819--827.
\bibitem{LN} R. Lidl and H. Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications, vol. 20, Cambridge University Press, 1997.
\bibitem{MS} G. McGuire and J. Sheekey, A characterization of the number of roots of linearized and projective polynomials in the field of coefficients, \emph{Finite Fields Appl.} \textbf{57} (2019), 68--91. \href{https://doi.org/10.1016/j.ffa.2019.02.003}{doi:10.1016/j.ffa.2019.02.003}.
\bibitem{MW} S. Mesnager and H. Wu, The differential and boomerang properties of a class of binomials, \emph{IEEE Trans. Inform. Theory} \textbf{71} (2025), 4854--4871. \href{https://doi.org/10.1109/TIT.2025.3550851}{doi:10.1109/TIT.2025.3550851}.
\bibitem{Serre} J.-P. Serre, Sur le nombre des points rationnels d'une courbe alg\'ebrique sur un corps fini, \emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{296} (1983), 397--402.
\bibitem{Silverman} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics, vol. 106, Springer, 2009.
\bibitem{Stichtenoth} H. Stichtenoth, \emph{Algebraic Function Fields and Codes}, 2nd ed., Graduate Texts in Mathematics, vol. 254, Springer, 2009.
\end{thebibliography}
\endgroup
\end{document}